\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools}
\usepackage[margin=27mm]{geometry}
\usepackage{microtype,booktabs,tabularx,enumitem,graphicx,placeins}
\usepackage[numbers,sort&compress]{natbib}
\usepackage{xcolor}
\usepackage[pdfstartview=,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\hypersetup{pdfauthor={Sida He},pdftitle={Stability and Convergence of a Regularized Immersed Boundary Method under Dynamic Cartesian Refinement. Part III: Fluid-Driven Rigid-Body Motion},pdfsubject={Research manuscript v0.1.1: two-way rigid-body coupling, regularized volume and surface constraints, numerical verification and Lean-checked algebra},pdfkeywords={immersed boundary, adaptive mesh refinement, Stokes, convergence, Lean, manufactured solution}}
\usepackage{fancyhdr}
\setlist{nosep,leftmargin=*}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\theoremstyle{remark}
\newcommand{\R}{\mathbb R}

\newcommand{\eps}{\varepsilon}

\newcommand{\curl}{\operatorname{curl}}
\newcommand{\divg}{\operatorname{div}}

\newcommand{\ip}[2]{\left(#1,#2\right)}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}

\DeclareMathOperator*{\esssup}{ess\,sup}

\title{Stability and Convergence of a Regularized\protect\\Immersed Boundary Method\protect\\under Dynamic Cartesian Refinement.\protect\\Part III: Fluid-Driven Rigid-Body Motion}
\author{Sida He\\[3pt]
\small Huawei Technologies Co., Ltd.\\
\small\href{mailto:hesida1@huawei.com}{\texttt{hesida1@huawei.com}}\\
\small ORCID: \href{https://orcid.org/0000-0003-0849-6592}{0000-0003-0849-6592}}
\date{27 October 2026\\\small Research preprint, version 0.1.1}
\begin{document}
\maketitle
\noindent{\small\textbf{Disclosure:} Primarily AI-generated text. The author reports no understanding of the proofs; see the disclosure at the end of this manuscript.}\par\medskip
\begin{abstract}
We study a conforming regularized immersed boundary discretization of
the two-dimensional Eulerian Stokes--Newton system for one freely
moving rigid body. Regularized interior moments complete the surface
constraints used for prescribed motion. Positive excess mass and
inertia define a fixed fluid--body kinetic inner product. A skew
inertial correction is derived from the fictitious rigid interior;
it has zero power but is necessary for the physical translational
momentum equation. The method advances the body configuration with
the preceding computed rigid velocity and then solves a linear joint
fluid--body step on a dynamically enriched Cartesian space. Exact
orthogonal transfer gives an energy identity independent of the
number of mesh changes. Interior and surface moment defects control
the discrepancy between the discrete background energy and physical
kinetic energy. A volume-preserving geometry comparison and a moving
coarse recovery family yield conditional joint convergence of the
fluid velocity, rigid velocity, and body configuration on an interval
with positive wall clearance. The error bound distinguishes the
energy norm after geometry alignment from the generally weaker
estimate at the same Eulerian points. The analysis assumes exact
integration and explicit strong-solution regularity; it does not
cover arbitrary density ratios or collisions. Manufactured coupled
computations, independent residual checks, and a Lean algebraic
companion document the numerical and formal verification scope.
\end{abstract}

\section{Introduction and scope}
Regularized immersed boundary methods couple Eulerian fluid variables
to a separately represented structure through regularized interpolation
and its adjoint force spreading \citep{peskin2002}. Parts~I and II of
this series \citep{parti2026,partii2026} analyzed one conforming
Cartesian realization under arbitrary changes of local enrichments,
first for fixed interfaces and then for prescribed rigid motion. This
paper makes the rigid motion an unknown. Translation and rotation are
determined by Newton's equations, and the numerical body configuration
therefore differs from the exact one. A convergence argument must
control that difference jointly with the fluid error.

The passage from prescribed to computed motion requires more than
inserting a numerical trajectory into the estimates of Part~II.
There the fictitious interior forcing was chosen to reproduce a known
rigid acceleration. Here that acceleration is unknown. Surface
constraints alone do not identify the interior fluid momentum with
the displaced rigid momentum. Fictitious-domain formulations enforce
interior rigidity and account for displaced-fluid inertia
\citep[Section 4]{glowinski2001}; the interior-inertia issue is also
explicit in regularized rigid-body IB formulations
\citep[Section II]{kallemov2016}. Accordingly, we add regularized
\emph{volume} moments to the regularized surface moments of Part~II.
The discrete interior is only approximately rigid. Its defect is
estimated rather than silently identified with zero.

There is substantial prior analysis of fluid-driven rigid motion.
San Mart\'{i}n et al.\ proved convergence of a fixed-mesh
Lagrange--Galerkin method \citep{sanmartin2005}. Legendre and Takahashi
derived joint fluid, rigid-velocity, and configuration error estimates
in an ALE formulation \citep[Theorem 3.5 and Section 4]{legendre2008}.
Discontinuous-density global formulations \citep{sanmartin2012} and
free-body penalization convergence \citep{bost2010} provide other
established approaches. In a fully Eulerian unfitted setting,
von Wahl and Richter analyzed a coupled vector-valued parabolic
equation and translational-motion ODE, including dynamic domain
error \citep{vonwahlrichter2023}. Their model omits the fluid
divergence constraint and body rotation, but its comparison of
numerical and exact geometry is a direct methodological precedent.
Thus neither coupled rigid-body convergence nor geometry comparison
is claimed to originate here.

Our energy argument builds on the usual cancellation of interface
power in multiplier formulations \citep{boffi2015,boffigastaldi2017}.
The background kinetic inner product uses positive \emph{excess}
mass and inertia. These assumptions restrict the present analysis
to sufficiently heavy bodies; they do not describe a physical
instability of lighter bodies. An additional skew term is needed
because the fluid equation uses the Eulerian Stokes derivative,
not the Navier--Stokes material acceleration. We derive that term
explicitly from the rigid interior. Its power vanishes, but omitting
it would change the translational momentum equation.

The numerical spaces and transfer principles retain the architecture
of Parts~I--II. Dynamic-space Stokes projection estimates
\citep{brenner2014}, stable adaptive transfers
\citep{lundquist2021}, and moving-boundary remeshing analysis
\citep{gawlik2015} supply the relevant context. We use exact
orthogonal projection in a fixed fluid--body mass inner product.
Every admissible local enrichment retains the entire coarse
Cartesian streamfunction space. A constructed coarse comparison
then removes any factor counting refinement and coarsening events.
The method does not include an error-based marking rule, and the
coarse grid itself is refined in a convergence sequence. Optimal
adaptive fictitious-domain and regularized-forcing results
\citep{berrone2019,heltai2023} address different questions.

Regularized IB convergence results of Mori and Liu--Mori
\citep{mori2008,liumori2012,liumori2014}, and prescribed-velocity
Stokes estimates of Li et al.\ \citep{lipan2025}, motivate careful
separation of bulk accuracy from boundary enforcement. Our constraints
use exact continuum convolution and cell moments, rather than a
particular sampled delta stencil. Regularization estimates
\citep{heltai2020} and Sobolev trace and approximation results
\citep{ern2021} are used explicitly in the defect bounds.
The background velocity spaces are generated by conforming bicubic
Hermite streamfunctions \citep{bfs2020}; the theorem is not a
convergence theorem for a conventional staggered-grid AMR solver.
Adaptive IB computations \citep{roma1999} and the dynamically
adaptive DLM--IB framework of Zeng et al.\ \citep{zeng2022} predate
this analysis and use different implementations.

For moving fluid equations, evolving-space formulations
\citep{alphonse2015,djurdjevac2023}, Eulerian unfitted analyses
\citep{lehrenfeld2019,burman2022moving,vonwahl2022}, and ALE
error estimates \citep{rao2025} provide further context. We use an
auxiliary volume-preserving map to compare the exact and computed
body configurations. This map is part of the proof, not a transport
step in the algorithm. In particular, the square-root continuity of
a trace with respect to interface displacement is not by itself a
closed estimate for an unknown trajectory. Geometry alignment must
first produce residuals linear in the configuration error.

Computational studies also illustrate why boundary and force
consistency deserve separate attention. He et al.\ developed an
immersed pressure treatment to mitigate penetration through thin
flexible structures in multiphase flow \citep{he2022multiphase}.
Zheng et al.\ studied prescribed flapping near a free surface
\citep{zheng2024swimmers}. IB calculations of backward-facing-step
flow \citep{yang2021step}, airfoil transition
\citep{chen2025airfoil}, and flexible canopies
\citep{he2022canopy} give additional application context. These
turbulent, multiphase, or deformable configurations are outside the
present model; their numerical observations are not premises of
our proofs.

The result concerns one planar rigid body on an interval with positive
wall clearance, positive excess mass and inertia, and a sufficiently
regular exact Stokes--Newton solution. It is a numerical analysis
conditional on that solution, not a new general existence theorem.
The distinction between energy error after geometry alignment and
energy error at the same Eulerian points is retained throughout:
moving a gradient jump can weaken the latter estimate. Exact
integration is assumed in the theorem. Numerical quadrature,
finite-precision constraints, and selected algebraic identities are
checked independently in the computational and Lean companions.

\section{A physical rigid-body model and its whole-box extension}
\label{sec:model}

\subsection{Exterior Stokes flow coupled to Newton's equations}
Let $\Omega=(0,1)^2$ and let $B_*\Subset\R^2$ be a fixed simply
connected body with connected $C^6$ boundary and centroid zero:
$\int_{B_*}x\,dx=0$. The body mass center is assumed to coincide with
this geometric centroid. Write
\[
 J=\begin{pmatrix}0&-1\\1&0\end{pmatrix},\qquad
 Q(\theta)=\begin{pmatrix}\cos\theta&-\sin\theta\\
                           \sin\theta&\cos\theta\end{pmatrix}.
\]
For a pose $q=(c,\theta)$, define
$B(q)=c+Q(\theta)B_*$, $F(q)=\Omega\setminus\overline{B(q)}$,
and $\Gamma(q)=\partial B(q)$. The normal $n_q$ points out of the
body into the fluid. The analysis concerns a smooth solution branch
on $[0,T]$ for which the body has a positive clearance from the outer
wall. Quantitative regularity assumptions used for convergence are
stated below; no convergence of numerical geometries is assumed.

Let the fluid density and viscosity be $\rho_f>0$ and $\mu>0$.
The physical body mass and scalar moment of inertia about $c$ are
$m_s>0$ and $I_s>0$. With $\xi=(V,\omega)$, set
\[
 \mathcal R_q\xi(x)=V+\omega J(x-c),\qquad b(t,x)=\mathcal R_{q(t)}\xi(t)(x).
\]
The pose satisfies
\begin{equation}\label{eq:kinematics}
 \dot c=V,\qquad \dot\theta=\omega.
\end{equation}
The exterior fluid equations, with an \emph{Eulerian} time derivative,
are
\begin{equation}\label{eq:physical-stokes}
 \begin{aligned}
 \rho_f\partial_tu-\divg\sigma&=f
                      &&\text{in }F(q(t)),\\
 \divg u&=0,
 &\sigma&=2\mu D(u)-pI,\qquad
 D(u)=\tfrac12(\nabla u+\nabla u^{\mathsf T}),\\
 u&=0&&\text{on }\partial\Omega,\\
 u&=b&&\text{on }\Gamma(q(t)).
 \end{aligned}
\end{equation}
Here $f(t,x)$ is a given ambient extension of the exterior force
density, whose restriction to $F(q(t))$ is used in the equation.
The external force and torque on the body are denoted by $F_e(t)$
and $T_e(t)$. Newton's equations are
\begin{equation}\label{eq:newton}
 \begin{aligned}
 m_s\dot V&=F_e+\int_{\Gamma(q)}\sigma n_q\,ds,\\
 I_s\dot\omega&=T_e+
         \int_{\Gamma(q)}J(x-c)\cdot\sigma n_q\,ds.
 \end{aligned}
\end{equation}
The fluid traction in these equations is the exterior stress acting
on the body. We do not replace it by an uncorrected force spread over
a fictitious interior.

Define the mass and inertia of the fluid displaced by the body,
and their excess-body counterparts, by
\begin{equation}\label{eq:excess-inertia}
 \begin{aligned}
 m_f&=\rho_f|B_*|,&
 I_f&=\rho_f\int_{B_*}|x|^2\,dx,\\
 m_e&=m_s-m_f>0,& I_e&=I_s-I_f>0.
 \end{aligned}
\end{equation}
The strict inequalities are assumptions of the method analyzed here.
For a homogeneous body they follow from a solid density larger than
the fluid density. They make the discrete background-domain mass
form positive even before interior rigidity is accurately enforced.
The result does not cover zero or negative excess inertia.

\subsection{The fixed positive product space}
Let
\[
 U=\{v\in H^1_0(\Omega)^2:\divg v=0\},
 \qquad \norm v_U=\norm{\nabla v}_{L^2(\Omega)},
 \qquad \mathbb V=U\times\R^2\times\R.
\]
The ambient kinetic-energy space is
$\mathbb H=L^2(\Omega)^2\times\R^2\times\R$.
For $X=(u,V,\omega)$ and $Y=(v,W,\eta)$, define
\begin{equation}\label{eq:mass-inner-product}
 (X,Y)_M=\rho_f\ip uv+m_e V\cdot W+I_e\omega\eta,
 \qquad \norm X_M^2=(X,X)_M.
\end{equation}
The inner product is independent of the pose and of every mesh and
moment partition. The viscous and gyroscopic forms are
\begin{equation}\label{eq:viscous-gyro}
 a(u,v)=2\mu\ip{D(u)}{D(v)},
 \qquad
 \mathcal G(\varpi;X,Y)=m_f\varpi(JV)\cdot W.
\end{equation}
For $u,v\in U$, integration by parts gives
$a(u,v)=\mu\ip{\nabla u}{\nabla v}$ on the whole box.
Also $\mathcal G(\varpi;X,Y)=-\mathcal G(\varpi;Y,X)$, and
$\mathcal G(\varpi;X,X)=0$.

Extend the physical fluid velocity into the body by $u=b$ and define
the continuous joint constraint space
\begin{equation}\label{eq:joint-continuous-space}
 \mathbb K(q)=\{(v,W,\eta)\in\mathbb V:
                v=\mathcal R_q(W,\eta)\text{ a.e. in }B(q)\}.
\end{equation}
The extension belongs to $U$ because the exterior and interior traces
match. Its distributional time derivative contains no surface delta:
the coefficient of such a term would be the velocity jump, which is
zero. The exact joint state lies in $\mathbb K(q(t))$.
For any joint test $Y$, let
\begin{equation}\label{eq:external-load}
 \mathcal L(t,q;Y)=\int_{F(q)}f(t,x)\cdot v(x)\,dx
                         +F_e(t)\cdot W+T_e(t)\eta.
\end{equation}

\begin{proposition}[The Eulerian fictitious-inertia correction]
\label{prop:physical-model}
For a sufficiently regular collision-free solution of
\eqref{eq:physical-stokes}--\eqref{eq:newton}, the rigid extension
satisfies
\begin{equation}\label{eq:wholebox-coupled}
 (\partial_tX,Y)_M+a(u,v)+\mathcal G(\omega;X,Y)
         =\mathcal L(t,q;Y),\qquad Y\in\mathbb K(q(t)).
\end{equation}
Conversely, the sufficiently regular constrained formulation
\eqref{eq:kinematics}, \eqref{eq:wholebox-coupled} gives the exterior
Stokes and physical Newton equations, with the exterior pressure
and traction understood in their usual weak sense.
\end{proposition}
\begin{proof}
Since $c'=V$, the Eulerian interior derivative is
\begin{equation}\label{eq:eulerian-rigid-derivative}
 \partial_tb=\dot V+\dot\omega J(x-c)-\omega JV.
\end{equation}
For a rigid interior test $v=W+\eta J(x-c)$, the zero-centroid
condition and rigid invariance of area and polar moment imply
\begin{equation}\label{eq:interior-inertia-calculation}
 \rho_f\int_{B(q)}\partial_tb\cdot v\,dx
       =m_f(\dot V-\omega JV)\cdot W+I_f\dot\omega\eta.
\end{equation}
Thus the whole-box fluid inertia, the excess body inertia, and
$\mathcal G(\omega;X,Y)$ sum to the exterior fluid inertia plus
$m_s\dot V\cdot W+I_s\dot\omega\eta$.
The strain of the rigid extension is zero in the body, so the
whole-box viscous form equals the exterior viscous form for these
states and tests. Integration of the exterior fluid equation by parts
produces the traction work
$\int_\Gamma\sigma n_q\cdot\mathcal R_q(W,\eta)$ on the left.
Substituting \eqref{eq:newton} proves \eqref{eq:wholebox-coupled}.

Conversely, tests with zero rigid component and fluid support in the
exterior give the Stokes equation. Any rigid test velocity admits a
solenoidal, outer-zero extension: multiply its affine/quadratic
streamfunction by a cutoff equal to one near the body and take its
curl. Subtracting the exterior fluid weak identity for these tests
from \eqref{eq:wholebox-coupled}, and using
\eqref{eq:interior-inertia-calculation}, gives both equations in
\eqref{eq:newton}.
\end{proof}

The extra term $m_f\omega JV$ is necessary for the Eulerian Stokes
model. Excess-inertia formulas derived with a material acceleration,
as in the classical distributed-multiplier formulation
\citep[Section 4]{glowinski2001}, cannot be transferred unchanged
after deleting advection. For the present planar rigid motion, this
additional term is gyroscopic and contributes no kinetic-energy work.

\subsection{Volume and surface reactions}
For consistency estimates we need an identity on the full test space,
not only on exactly rigid tests. Under the same regularity, choose
the interior pressure to be zero and set
\begin{equation}\label{eq:reaction-representatives}
 \lambda_B=-\rho_f\partial_tb\quad\text{in }B(q),
 \qquad \lambda_\Gamma=\sigma n_q\quad\text{on }\Gamma(q).
\end{equation}
Then, for every $Y=(v,W,\eta)\in\mathbb V$, with $\zeta=(W,\eta)$,
\begin{equation}\label{eq:full-reaction}
 \begin{split}
 (\partial_tX,Y)_M+a(u,v)+\mathcal G(\omega;X,Y)
 &+\int_{B(q)}\lambda_B\cdot(v-\mathcal R_q\zeta)\,dx\\
 &+\int_{\Gamma(q)}\lambda_\Gamma\cdot
                  (\gamma_qv-\mathcal R_q\zeta)\,ds
       =\mathcal L(t,q;Y).
 \end{split}
\end{equation}
Indeed, the volume reaction cancels the fictitious interior fluid
inertia in the fluid equation. In the rigid equation its opposite
work restores the displaced-fluid inertia in
\eqref{eq:interior-inertia-calculation}; the gyroscopic term restores
the remaining $m_f\omega JV$. The surface reaction supplies the
physical exterior traction. This proves the identity by direct
substitution, without an inf--sup or multiplier-convergence theorem.
The displayed pair is one convenient continuous representative;
neither uniqueness of all reaction representations nor convergence
of discrete multipliers is needed below.

Surface velocity constraints alone do not ensure that an unsteady
fictitious interior has the rigid angular momentum used in
\eqref{eq:interior-inertia-calculation}; this issue is also discussed
by \citet{kallemov2016}. The discrete method therefore uses both
volume and surface moments. At a finite resolution its interior
rigidity is approximate, and its positive energy must be interpreted
as a surrogate, as quantified in
Proposition~\ref{prop:surrogate-physical-energy}.

\subsection{Physical energy of the continuous model}
For an exactly rigid extended state, the mass energy is precisely
the physical kinetic energy:
\begin{equation}\label{eq:continuous-physical-energy}
 \tfrac12\norm X_M^2
   =\frac{\rho_f}{2}\int_{F(q)}|u|^2\,dx
                       +\frac{m_s}{2}|V|^2+\frac{I_s}{2}\omega^2.
\end{equation}
Testing \eqref{eq:wholebox-coupled} by $X$ gives
\begin{equation}\label{eq:continuous-coupled-energy}
 \frac d{dt}\frac12\norm X_M^2+a(u,u)
                        =\mathcal L(t,q;X).
\end{equation}
The moving exterior does not leave an unaccounted kinetic-energy
flux in this identity. On the interface $u=b$ and
\[
 \int_{\Gamma(q)}|b|^2b\cdot n_q\,ds
       =\int_{B(q)}\divg(|b|^2b)\,dx=0,
\]
because $\divg b=0$ and
$b\cdot(\nabla b)b=b\cdot(\omega J)b=0$ pointwise.
The Reynolds-transport boundary term therefore vanishes after
integration. Finally $D(u)=0$ in the rigid interior, so
$a(u,u)=2\mu\int_{F(q)}|D(u)|^2$ is the physical fluid dissipation.

\section{Regularized volume and surface constraints}
\label{sec:constraints}

The surface-only constraints of Parts~I--II are completed by interior
moments. This is a change of the discrete method, not an inference that
surface no-slip makes the fictitious interior rigid. Interior constraints
are standard in fictitious-domain rigid-body formulations
\citep{glowinski2001,kallemov2016}; the particular regularized moments
and their defects are specified here.

Let $\xi=(V,\omega)$ and write
$\mathcal R_q\xi(x)=V+\omega J(x-c)$.
For $v\in U$, let $Ev$ be its zero extension and set
$\mathcal J_\eps v=\rho_\eps*Ev$, where $\rho$ is the nonnegative,
even, smooth unit-mass kernel supported in the unit ball used in
Part~II. All kernel supports considered below stay inside $\Omega$.
Let $\mathcal C$ partition $B(q)$ into volume cells, with maximum
diameter $\kappa$, and let $\mathcal P$ partition $\Gamma(q)$ into
arclength panels, with maximum length $\ell$. We require the local
Poincare inequality
\[
 \|z-z_C\|_{L^2(C)}\le C_{\rm vol}\kappa
                   \|\nabla z\|_{L^2(C)},\qquad
 z_C=|C|^{-1}\int_Cz,
\]
with one constant for all volume cells and runs. Convex cells have
such a diameter bound even when they are thin, by the
Payne--Weinberger inequality \citep{payneweinberger1960}. In particular, a convex
reference body intersected with Cartesian squares, followed by the
rigid map, provides admissible partitions. For a nonconvex smooth body
one may use transported reference partitions satisfying this inequality.
Denote volume and surface cell-average projectors by $\Pi_{\mathcal C}$
and $\Pi_{\mathcal P}$.

In the retained-coarse Cartesian velocity space $X_{h,\mathcal A}$
of Part~II, define the linear joint constraint space
\begin{equation}\label{eq:joint-discrete-space}
 \begin{split}
 \mathbb K_h(q)=\{(v_h,\zeta)\in X_{h,\mathcal A}\times\R^3:\quad
 &\Pi_{\mathcal C}(\mathcal J_\eps v_h-\mathcal R_q\zeta)=0,\\
 &\Pi_{\mathcal P}\gamma_q
       (\mathcal J_\eps v_h-\mathcal R_q\zeta)=0\}.
 \end{split}
\end{equation}
The parameters $\mathcal A,\eps,\mathcal C,\mathcal P$ are suppressed
in the notation and may change at every step. These are exact integral
constraints in the theorem; their quadrature realization is assessed
separately in the numerical section. They neither assume nor imply
linear independence of multiplier rows.
Throughout, $\bar\eps$, $\bar\kappa$, and $\bar\ell$ denote maxima
over all configurations of a run, including the initialization at
$n=0$.

The coarse lift $L_{h,q}\zeta$ of Lemma~\ref{lem:joint-lift} equals
$\mathcal R_q\zeta$ throughout the body and all relevant kernel
supports, and satisfies
\[
 \|L_{h,q}\zeta\|_U\le C|\zeta|.
\]
Consequently $(L_{h,q}\zeta,\zeta)\in\mathbb K_h(q)$ for every
$\zeta$, irrespective of the local enrichment or moment partitions.
For $Y_h=(v_h,\zeta)\in\mathbb K_h(q)$, put
$w_h=v_h-L_{h,q}\zeta$ and
$\|Y_h\|_{\mathbb V}=\|v_h\|_U+|\zeta|$.

\begin{lemma}[Interior rigidity and physical surface defects]
\label{lem:volume-surface-defect}
Uniformly over the admissible configurations and partitions,
\begin{align}
 \|v_h-\mathcal R_q\zeta\|_{L^2(B(q))}
    &\le C(\eps+\kappa)\|Y_h\|_{\mathbb V},
       \label{eq:volume-defect}\\
 \|\gamma_qv_h-\mathcal R_q\zeta\|_{L^2(\Gamma(q))}
    &\le C(\sqrt\eps+\sqrt\ell)\|Y_h\|_{\mathbb V}.
       \label{eq:surface-defect}
\end{align}
\end{lemma}
\begin{proof}
Polynomial reproduction by the lift and the zero first moment of the
kernel give $\Pi_{\mathcal C}\mathcal J_\eps w_h=0$ and
$\Pi_{\mathcal P}\gamma_q\mathcal J_\eps w_h=0$.
The first-order mollification estimate and Young's inequality
\citep[Lemmas 3--4]{heltai2020} imply
\[
 \|w_h-\mathcal J_\eps w_h\|_{L^2(\Omega)}
       \le C\eps\|w_h\|_U,
 \qquad
 \|\nabla\mathcal J_\eps w_h\|_{L^2(\R^2)}
       \le\|w_h\|_U.
\]
Apply the volume-cell Poincare inequality to
$\mathcal J_\eps w_h$ and sum its squared bounds. The triangle
inequality proves
$\|w_h\|_{L^2(B(q))}\le C(\eps+\kappa)\|w_h\|_U$.
On $B(q)$, $w_h=v_h-\mathcal R_q\zeta$.

The multiplicative trace estimate on a uniform tubular neighborhood
gives
$\|\gamma_q(w_h-\mathcal J_\eps w_h)\|_{L^2(\Gamma(q))}
\le C\sqrt\eps\|w_h\|_U$.
The fractional Poincare inequality on the panels, together with the
uniform $H^{1/2}$ trace bound for $\mathcal J_\eps w_h$, gives
$\|\gamma_q\mathcal J_\eps w_h\|_{L^2(\Gamma(q))}
\le C\sqrt\ell\|w_h\|_U$.
These are precisely the fixed-configuration ingredients of the trace
proof in Part~II \citep{partii2026}; see also
\citet[Theorem 3.10, Lemmas 3.26 and 12.15]{ern2021}.
Finally $\|w_h\|_U\le C\|Y_h\|_{\mathbb V}$ proves both claims.
\end{proof}

\begin{lemma}[Uniform control of rigid test velocities]
\label{lem:joint-coercivity}
There is $\kappa_0>0$, independent of the fluid mesh and regularization
width, such that, for $\kappa\le\kappa_0$ and
$(v_h,\zeta)\in\mathbb K_h(q)$,
\[
 |\zeta|\le C\|v_h\|_{L^2(\Omega)}\le C\|v_h\|_U,
 \qquad \|(v_h,\zeta)\|_{\mathbb V}\le C\|v_h\|_U.
\]
\end{lemma}
\begin{proof}
Since the reference centroid is zero,
\[
 \|\mathcal R_q(W,\eta)\|_{L^2(B(q))}^2
 =|B_*||W|^2+\left(\int_{B_*}|x|^2dx\right)|\eta|^2
 \ge c_B^2|(W,\eta)|^2
\]
for a fixed $c_B>0$. The volume constraint, contractivity of the cell
average projector, and convolution boundedness imply
\[
 \|\Pi_{\mathcal C}\mathcal R_q\zeta\|_{L^2(B(q))}
 =\|\Pi_{\mathcal C}\mathcal J_\eps v_h\|_{L^2(B(q))}
 \le\|v_h\|_{L^2(\Omega)}.
\]
The cell Poincare inequality applied to the affine rigid field gives
$\|(I-\Pi_{\mathcal C})\mathcal R_q\zeta\|_{L^2(B(q))}
\le C\kappa|\eta|$. Thus
$c_B|\zeta|\le\|v_h\|_0+C\kappa|\zeta|$.
Choose $C\kappa_0\le c_B/2$ and absorb the last term. The fixed-box
Poincare inequality completes the proof.
\end{proof}

\begin{proposition}[What the discrete energy represents]
\label{prop:surrogate-physical-energy}
For a joint state $X_h=(u_h,V_h,\omega_h)\in\mathbb K_h(q)$,
let $E_M(X_h)=\tfrac12\|X_h\|_M^2$ be the positive background-domain
energy from Section~\ref{sec:model}, and define
\[
 E_{\rm phys}(X_h;q)=\frac{\rho_f}{2}\|u_h\|_{L^2(F(q))}^2
                   +\frac {m_s}2|V_h|^2+\frac {I_s}2|\omega_h|^2.
\]
Then
\begin{equation}\label{eq:energy-discrepancy}
 E_M(X_h)-E_{\rm phys}(X_h;q)
 =\frac{\rho_f}{2}\int_{B(q)}
       (u_h-\mathcal R_q\xi_h)\cdot
       (u_h+\mathcal R_q\xi_h)\,dx.
\end{equation}
In particular, bounds on
$\max_n\|X_h^n\|_M$ and
$\sum_n\tau_n\|X_h^n\|_{\mathbb V}^2$ imply
\[
 \sum_n\tau_n
  |E_M(X_h^n)-E_{\rm phys}(X_h^n;q_n)|
     \le C(\bar\eps+\bar\kappa).
\]
This statement alone is time-integrated; it does not assert uniform
nodal convergence of the two energies.
\end{proposition}
\begin{proof}
The reference centroid is zero and rigid maps preserve area and polar
moment. Thus
$\rho_f\int_{B(q)}|\mathcal R_q\xi_h|^2
 =m_f|V_h|^2+I_f|\omega_h|^2$.
Subtract the two definitions, use the excess masses
$m_e=m_s-m_f$, $I_e=I_s-I_f$, and factor the difference of squares.
Cauchy--Schwarz, \eqref{eq:volume-defect}, and the positive mass norm
give the asserted time-integrated estimate.
\end{proof}

\section{Joint recovery and alignment of two rigid configurations}
\label{sec:approximation}

Fix a compact family of collision-free configurations containing a
neighborhood of the exact trajectory. All bodies in this family have
a common positive clearance from the outer wall. Constants in this
section are uniform on this family. Angles are represented by real
continuous lifts, rather than reduced modulo $2\pi$.

\subsection{Retained Cartesian spaces and a joint lift}
For $h=1/M$, let $S_h\subset H^2_0(\Omega)$ be the clamped bicubic
Hermite space on the uniform Cartesian grid. Its vertex data are
$\psi,\psi_x,\psi_y,\psi_{xy}$. On an enriched coarse cell $K$, add
the four center degrees of freedom of its subdivision into four
squares, keeping the value and gradient zero on $\partial K$.
Writing this local space as $B_h(K)$, set
\[
 X_{h,\mathcal A}=\curl\left(S_h+\sum_{K\in\mathcal A}B_h(K)\right),
 \qquad \curl\psi=(\psi_y,-\psi_x).
\]
Every configuration contains $\curl S_h$ and is a conforming subspace
of $U$. This is the concrete retained-coarse construction of
Parts~I--II, based on Cartesian Bogner--Fox--Schmit interpolation
\citep{bfs2020,partii2026}. Its coarse interpolant satisfies
\begin{equation}\label{eq:joint-hermite}
 \|I_h\psi-\psi\|_{H^j}\le Ch^{4-j}\|\psi\|_{H^4},
 \qquad j=1,2.
\end{equation}

Choose a fixed $\chi\in C_c^5(\Omega)$ equal to one on a
neighborhood of every body in the admissible configuration family.
The plateau includes a fixed-width neighborhood of their union.
With $x_*=(1/2,1/2)$, $r=x-x_*$, and $\zeta=(W,\eta)$, put
\begin{equation}\label{eq:joint-lifting-definition}
 \begin{aligned}
 \beta_q(\zeta)&=W-\eta J(c-x_*),\\
 p_{q,\zeta}(x)&=\beta_{q,1}(\zeta)r_2
             -\beta_{q,2}(\zeta)r_1-\tfrac12\eta|r|^2,\\
 L_q\zeta&=\curl(\chi p_{q,\zeta}),\qquad
 L_{h,q}\zeta=\curl I_h(\chi p_{q,\zeta}).
 \end{aligned}
\end{equation}
This fixes the additive normalization before multiplication by the
cutoff. Direct differentiation gives $\curl p_{q,\zeta}
=\mathcal R_q\zeta$.

\begin{lemma}[A common joint rigid lift]\label{lem:joint-lift}
For sufficiently small $h+\bar\eps$, the coarse lift
$L_{h,q}\zeta$ equals $\mathcal R_q\zeta$ on every admissible body
and throughout every regularization support centered in that body or
on its boundary. Consequently
$(L_{h,q}\zeta,\zeta)\in\mathbb K_h(q)$, independently of the
enrichments and both moment partitions. Uniformly in $q$,
\[
 \|L_{h,q}\zeta\|_U\le C|\zeta|,\qquad
 \|(L_{h,q}-L_q)\zeta\|_U\le Ch^2|\zeta|,
 \quad \|(L_{h,q}-L_q)\zeta\|_0\le Ch^3|\zeta|.
\]
For a Lipschitz path $q(t)$ and $\zeta\in H^1(0,T;\R^3)$,
\begin{equation}\label{eq:joint-lift-time}
 \|\partial_t[(L_{h,q(t)}-L_{q(t)})\zeta(t)]\|_{L^2_tL^2_x}
 \le Ch^3(1+\|q'\|_{L^\infty})\|\zeta\|_{H^1_t}.
\end{equation}
\end{lemma}
\begin{proof}
Every cell meeting a kernel support lies within
$\bar\eps+\sqrt2h$ of the admissible body union. On such cells
$\chi p_{q,\zeta}=p_{q,\zeta}$, a quadratic reproduced exactly
by Hermite interpolation. Unit mass and zero first moment of the
kernel preserve its affine curl. The same argument covers interior
cells. The estimates follow from \eqref{eq:joint-hermite}; the
coefficients of $p_{q(t),\zeta(t)}$ have $H^1$ time derivatives
controlled by the right-hand side of \eqref{eq:joint-lift-time}.
Only the fixed interpolant $I_h$ is commuted with differentiation.
\end{proof}

\subsection{Volume-preserving configuration alignment}
The comparison follows the cutoff solenoidal-flow construction of
\citet[Section 4.1]{legendre2008}, together with the transformed rigid
velocities in their Section 4.2. We give its realization and the
continuous-time bounds needed for the present Cartesian recovery.
For two sufficiently close configurations $q=(c,\theta)$ and
$\widehat q=(\widehat c,\widehat\theta)$, set
$d_q=|\widehat c-c|+|\widehat\theta-\theta|$ and
$O=Q(\widehat\theta-\theta)$. A comparison of velocities on the
two different bodies must account for their geometry. Merely shifting
a trace estimate would introduce $\sqrt{d_q}$ into the error equation
and would not yield the Gronwall estimate used below.

\begin{lemma}[Constructive solenoidal alignment]\label{lem:alignment}
There is a smooth volume-preserving diffeomorphism
$\Psi=\Psi(q,\widehat q):\Omega\to\Omega$, equal to the identity
near the outer wall and satisfying
\begin{equation}\label{eq:alignment-rigid-region}
 \Psi(x)=\widehat c+O(x-c)
 \quad\text{on a fixed-width neighborhood of }\overline{B(q)}.
\end{equation}
For every fixed finite $k$, uniformly for small $d_q$,
\begin{equation}\label{eq:alignment-estimates}
 \|\Psi-\mathrm{id}\|_{W^{k,\infty}}
 +\|\Psi^{-1}-\mathrm{id}\|_{W^{k,\infty}}\le C_kd_q.
\end{equation}
For Lipschitz paths $q(t),\widehat q(t)$ with bounded speeds,
\begin{equation}\label{eq:alignment-time}
 \|\partial_t\Psi\|_{W^{k,\infty}}
 \le C_k(d_q+|\widehat q'-q'|)
 \quad\text{a.e.}
\end{equation}
The Piola map
\begin{equation}\label{eq:piola-map}
 (\mathcal T_\Psi v)(\Psi(x))=D\Psi(x)v(x)
\end{equation}
preserves $U$ and maps the exact joint space at $q$ to that at
$\widehat q$, with rigid velocity transformed by
$(V,\omega)\mapsto(OV,\omega)$.
\end{lemma}
\begin{proof}
Let $\Delta c=\widehat c-c$, $\Delta\theta=\widehat\theta-\theta$,
$c_s=c+s\Delta c$, and $\theta_s=\theta+s\Delta\theta$,
for $0\le s\le1$. Extend the rigid $s$-velocity
$\Delta c+\Delta\theta J(x-c_s)$ by the compactly supported
streamfunction formula \eqref{eq:joint-lifting-definition}, but use
a separate auxiliary cutoff $\chi_A\in C_c^\infty(\Omega)$ with
the same plateau, and call the resulting field $H_s$. The $C^5$
cutoff used in the numerical lift is not required to be smooth to
all orders. Define $\Psi$ as
the time-one map of $\partial_s\Psi_s=H_s\circ\Psi_s$,
$\Psi_0=\mathrm{id}$. Smallness of $d_q$ keeps all intermediate
rigid neighborhoods in the plateau. Uniqueness of this ordinary
differential equation then gives \eqref{eq:alignment-rigid-region}.
The field $H_s$ is divergence free and zero near the outer wall.
The Jacobian equation gives $\det D\Psi_s=1$.

All spatial derivatives of $H_s$ are bounded by $C_kd_q$.
Differentiating its coefficients along the physical time paths gives
$\|\partial_tH_s\|_{W^{k,\infty}}
\le C_k(d_q+|\widehat q'-q'|)$.
The differentiated flow equations, Gronwall's inequality on
$0\le s\le1$, and the backward flow yield
\eqref{eq:alignment-estimates}--\eqref{eq:alignment-time}.
These estimates use the geometric clearance, not a regularization
width. Finally, change of variables in the distributional divergence
identity proves that \eqref{eq:piola-map} preserves solenoidality.
Near the body $D\Psi=O$, and $OJ=JO$ in two dimensions, so
\[
 O\mathcal R_q(V,\omega)(x)
  =OV+\omega J(\Psi(x)-\widehat c).
\]
This proves the claimed rigid trace and interior transformation.
\end{proof}

\subsection{Recovery of a whole rigid interior}
Let $q(t)$ now be any Lipschitz admissible path. Consider
$\widetilde X(t)=(\widetilde u(t),\widetilde\xi(t))\in\mathbb K(q(t))$
with $\widetilde\xi\in H^1_t$ and bounded speed of $q$.
Set $w=\widetilde u-L_q\widetilde\xi$. It vanishes on the entire
body, not just its boundary. Suppose $w\in H^1_tL^2_x$, its
piecewise $W^{3,\infty}$ norm is uniformly bounded, and the piecewise
$W^{3,\infty}$ norm of its Eulerian derivative is in $L^2_t$.

\begin{lemma}[Joint common recovery]\label{lem:joint-recovery}
Put $\delta=4(\bar\eps+\sqrt2h)$. For small $\delta$ there is a
trajectory $Z_h(t)=(z_h(t),\widetilde\xi(t))$ in every current
joint discrete space, independent of both moment partitions and
the enrichment history, for which
\begin{equation}\label{eq:joint-recovery-estimate}
 \sup_t\|z_h-\widetilde u\|_U
 +\|\partial_t(z_h-\widetilde u)\|_{L^2_tL^2_x}
 \le C\sqrt\delta,
 \qquad
 \sup_t\|z_h-\widetilde u\|_0\le C\delta^{3/2}.
\end{equation}
The constant depends on the displayed regularity bounds,
$\|\widetilde\xi\|_{H^1}$, and $\|q'\|_{L^\infty}$, but on no
acceleration of $q$.
\end{lemma}
\begin{proof}
Let $\curl\psi=w$, with outer clamping. Since $w=0$ in the
connected body, $\psi$ is a scalar $c_\psi(t)$ there. With signed
distance $d(t,x)$ and a smooth cutoff $\chi_0$ equal to one on
$[-1,1]$ and zero outside $[-2,2]$, set
\[
 \psi_\delta=\psi-\chi_0(d/\delta)(\psi-c_\psi)
 \quad\text{near the interface},\qquad
 z_h=\curl I_h\psi_\delta+L_{h,q}\widetilde\xi.
\]
The streamfunction is unchanged away from the interface tube and
is constant throughout the body and the $\delta$ collar. Every
coarse cell meeting the body or a regularization support lies in
this constant region, possibly together with its original constant
interior. Thus the centered coarse velocity is zero on the entire
body and all its kernel supports. Both sets of moments therefore
vanish exactly, and Lemma~\ref{lem:joint-lift} completes membership.

For completeness, the width-dependent estimates are the moving
collar estimates of Part~II \citep{partii2026}, and require only
a Lipschitz configuration path. Writing $r=\psi-c_\psi$, one has
$r=O(d^2)$, $\nabla r=O(d)$, and $r_t=O(d)$.
The last assertion follows from the moving trace identity
$c_\psi'=\psi_t|_{\Gamma(t)}$, since
$\nabla\psi|_{\Gamma(t)}=0$.
The Eulerian derivative is
\[
 (\psi_\delta-\psi)_t
 =-\chi_0(d/\delta)r_t
  -\delta^{-1}\chi_0'(d/\delta)d_t r.
\]
The support has area $O(\delta)$; these quadratic and linear
vanishing orders give the streamfunction bounds
\[
 \|\psi_\delta-\psi\|_{H^2}=O(\sqrt\delta),\quad
 \|\psi_\delta-\psi\|_{H^1}=O(\delta^{3/2}),\quad
 \|(\psi_\delta-\psi)_t\|_{L^2_tH^1_x}=O(\sqrt\delta).
\]
The corresponding $H^4$ norms of $\psi_\delta$ and
$\psi_{\delta,t}$ are $O(1+\delta^{-3/2})$ in $L^\infty_t$
and $O(1+\delta^{-5/2})$ in $L^2_t$.
Here $d_t=-(c'+\theta'J(x-c))\cdot\nabla d$ has the necessary
uniform spatial bounds using only $q'$, not $q''$.
The fixed Hermite errors in \eqref{eq:joint-hermite} are thus
$h^2\delta^{-3/2}$ in the velocity $H^1$ norm and
$h^3\delta^{-5/2}$ in the time-derivative velocity $L^2$ norm.
Both are at most $C\sqrt\delta$. The lifting errors from
Lemma~\ref{lem:joint-lift} are smaller. This proves
\eqref{eq:joint-recovery-estimate}. The moving-cutoff derivative
has been included explicitly; no commutation of a time-dependent
recovery map with differentiation is asserted.
\end{proof}

\begin{lemma}[Alignment errors at the same physical points]
\label{lem:alignment-physical-norms}
Suppose $u\in U$ is piecewise $W^{2,\infty}$ across $\Gamma(q)$.
For small $d_q$,
\begin{equation}\label{eq:alignment-physical-norms}
 \|\mathcal T_\Psi u-u\|_0\le Cd_q\|u\|_{H^1},\qquad
 \|\mathcal T_\Psi u-u\|_U
 \le C\sqrt{d_q}\,
   (\|u\|_{W^{2,\infty}(B(q))}+\|u\|_{W^{2,\infty}(F(q))}).
\end{equation}
\end{lemma}
\begin{proof}
Integrating $u$ along the alignment flow, whose velocity is
$O(d_q)$, proves the $L^2$ bound; the factor $D\Psi-I$ is also
$O(d_q)$. For the gradient bound, remove the $Cd_q$ interface
tube. Off this tube, an alignment trajectory remains in one smooth
phase, and its gradient difference is $O(d_q)$ by the chain rule.
Inside the tube, both endpoint gradients are bounded and its area
is $O(d_q)$, giving the stated square-root bound. The map is the
identity near the outer wall. This estimate allows a jump of the
first derivatives across the fluid--rigid interface.
\end{proof}

\section{A coupled Cartesian scheme and its exact energy law}
\label{sec:coupled-energy}

\subsection{Known geometry at each linear solve}
Choose $0=t_0<\cdots<t_N=T$ and set $\tau_n=t_n-t_{n-1}$.
Given $q_0$ and a compatible exact initial state $X_0$, initialize
by the joint mass projection $X_h^0=P_M^0X_0$ at the pose $q_0$.
For $n\ge1$, first update the pose using the previous computed body
velocity:
\begin{equation}\label{eq:pose-update}
 c_n=c_{n-1}+\tau_n V_h^{n-1},\qquad
 \theta_n=\theta_{n-1}+\tau_n\omega_h^{n-1}.
\end{equation}
The angle is represented as a real-valued continuous angle.
The piecewise affine pose reconstruction has derivative
$\dot q_h=(V_h^{n-1},\omega_h^{n-1})$ on the $n$th interval.
The coupled velocity solve below therefore uses a known pose, while
its new body velocity determines the following pose update.

At $q_n$ choose any admitted Cartesian enrichment, kernel width,
volume-cell partition, and surface-panel partition. Write
\[
 \mathbb K_h^n=\mathbb K_h(q_n),\qquad
 P_M^n:\mathbb H\longrightarrow\mathbb K_h^n
\]
for the current joint space of \eqref{eq:joint-discrete-space} and
its orthogonal projector in \eqref{eq:mass-inner-product}.
All the indicated parameters may change at every time step. The
projection is in the combined fluid and rigid-body energy metric.
The same physical bulk mass integrals are used in every configuration.

Let $f^n$, $F_e^n$, and $T_e^n$ be approximations of the external
data on the interval. The primary choice is their exact time average
as ambient data; the fluid integral is taken on the \emph{current}
exterior region:
\begin{equation}\label{eq:discrete-load}
 \mathcal L^n(Y)=\int_{F(q_n)}f^n(x)\cdot v(x)\,dx
                         +F_e^n\cdot W+T_e^n\eta.
\end{equation}
The scheme finds $X_h^n=(u_h^n,V_h^n,\omega_h^n)\in\mathbb K_h^n$
such that
\begin{equation}\label{eq:coupled-scheme}
 \left(\frac{X_h^n-P_M^nX_h^{n-1}}{\tau_n},Y_h\right)_M
       +a(u_h^n,v_h)
       +\mathcal G(\omega_h^{n-1};X_h^n,Y_h)
       =\mathcal L^n(Y_h),\qquad Y_h\in\mathbb K_h^n.
\end{equation}
The previous angular velocity is a known coefficient of a skew
operator, whereas the current translational velocity is unknown in
that operator. Both fluid and rigid velocities are solved together.

For a current test, orthogonality gives
$(P_M^nX_h^{n-1},Y_h)_M=(X_h^{n-1},Y_h)_M$.
Thus \eqref{eq:coupled-scheme} can be assembled directly using the
cross-space mass pairing with the full previous state, without
performing a separate projection solve.
For each admissible current geometry the linear system has a unique
joint state: its bilinear form evaluated on $(Y_h,Y_h)$ equals
$\tau_n^{-1}\norm{Y_h}_M^2+a(v_h,v_h)>0$ for $Y_h\ne0$.
The skew term does not change this coercivity. This statement is
independent of the rank of the multiplier constraint matrix.

The geometric algorithm is considered until a configuration leaves
the collision-free region used by the analysis. Stability below holds
on every admissible prefix. The convergence argument closes the
geometry bound against the assumed collision-free exact branch for
sufficiently small discretization parameters; collision avoidance is
not an extra conclusion of the energy identity alone.

\subsection{Cancellation of the coupled reactions}
Opposite fluid and structural work is the standard multiplier
energy mechanism \citep{boffi2015,boffigastaldi2017}. Here it is
applied to both regularized volume and surface moments in the same
positive fluid--body mass space.
Let $b_h^n(Y_h,\Lambda_h)$ be the sum of the current volume and
surface moment pairings of
$\mathcal J_{\eps_n}v_h-\mathcal R_{q_n}(W_h,\eta_h)$ with the two
multiplier components. The equivalent mixed formulation on
$X_{h,\mathcal A^n}\times\R^3$ is
\begin{align}
 \left(\frac{X_h^n-X_h^{n-1}}{\tau_n},Y_h\right)_M
  +a(u_h^n,v_h)+\mathcal G(\omega_h^{n-1};X_h^n,Y_h)
  +b_h^n(Y_h,\Lambda_h^n)&=\mathcal L^n(Y_h),
       \label{eq:coupled-mixed}\\
 b_h^n(X_h^n,\Upsilon_h)&=0
       \qquad\text{for all }\Upsilon_h.\nonumber
\end{align}
The minus rigid velocity in each moment is essential: the same
reaction acts with opposite fluid and body work. Testing by $X_h^n$
annuls the entire reaction term exactly, including the interior
moments. A multiplier exists because the residual of the constrained
solution vanishes on the kernel of the finite-dimensional constraint
map and hence belongs to the range of its transpose. It may be
nonunique. No estimate of this multiplier is used in the energy or
velocity-convergence arguments.

\subsection{Exact identity and bounds independent of mesh history}
\begin{theorem}[Coupled discrete energy]
\label{thm:coupled-energy}
Every step of \eqref{eq:coupled-scheme} satisfies
\begin{equation}\label{eq:coupled-energy}
 \begin{split}
 \norm{X_h^n}_M^2-\norm{X_h^{n-1}}_M^2
  +\norm{X_h^n-X_h^{n-1}}_M^2
  +2\tau_n a(u_h^n,u_h^n)
       =2\tau_n\mathcal L^n(X_h^n).
 \end{split}
\end{equation}
Moreover,
\begin{equation}\label{eq:coupled-loss-splitting}
 \begin{split}
 \norm{X_h^n-X_h^{n-1}}_M^2
  =\norm{X_h^n-P_M^nX_h^{n-1}}_M^2
       +\norm{(I-P_M^n)X_h^{n-1}}_M^2.
 \end{split}
\end{equation}
Let $\ell_f^n\in U'$ denote the fluid part of \eqref{eq:discrete-load},
and put
\[
 A_N=\sum_{n=1}^N\tau_n
        \left(\frac{|F_e^n|^2}{m_e}
                         +\frac{|T_e^n|^2}{I_e}\right)^{1/2},
 \qquad
 B_N=\norm{X_h^0}_M^2+
                     \mu^{-1}\sum_{n=1}^N\tau_n\norm{\ell_f^n}_{U'}^2.
\]
Then
\begin{equation}\label{eq:coupled-stability}
 \begin{split}
 \max_{0\le n\le N}\norm{X_h^n}_M^2
   +\sum_{n=1}^N\norm{X_h^n-X_h^{n-1}}_M^2
   +\mu\sum_{n=1}^N\tau_n\norm{u_h^n}_U^2
       \le C(B_N+A_N^2),
 \end{split}
\end{equation}
with an absolute constant $C$. No time-step restriction, smallness
of the moment widths, bound on the number of mesh changes, or
multiplier inf--sup condition is required for this estimate.
\end{theorem}
\begin{proof}
Test \eqref{eq:coupled-scheme} with $X_h^n$. The projection may be
removed inside this pairing. The skew term is zero, and the identity
$2(X-Y,X)_M=\norm X_M^2-\norm Y_M^2+\norm{X-Y}_M^2$
proves \eqref{eq:coupled-energy}. The vector
$(I-P_M^n)X_h^{n-1}$ is orthogonal to the current space, which contains
$X_h^n-P_M^nX_h^{n-1}$. Pythagoras proves
\eqref{eq:coupled-loss-splitting}.

Write $\beta_n=(|F_e^n|^2/m_e+|T_e^n|^2/I_e)^{1/2}$.
Cauchy--Schwarz in the rigid mass norm gives
\[
 |F_e^n\cdot V_h^n+T_e^n\omega_h^n|
       \le\beta_n\norm{X_h^n}_M.
\]
Use $a(u_h^n,u_h^n)=\mu\norm{u_h^n}_U^2$ and apply Young's
inequality only to the fluid work. Summing the energy identity through
step $k$ gives
\begin{equation}\label{eq:prefix-energy-bound}
 \norm{X_h^k}_M^2
  +\sum_{n=1}^k\norm{X_h^n-X_h^{n-1}}_M^2
  +\mu\sum_{n=1}^k\tau_n\norm{u_h^n}_U^2
       \le B_N+2\sum_{n=1}^k\tau_n\beta_n\norm{X_h^n}_M.
\end{equation}
Let $Z=\max_{0\le n\le N}\norm{X_h^n}_M$. If the maximum is
attained at zero, $Z^2\le B_N$. Otherwise choose a maximizing index
in \eqref{eq:prefix-energy-bound} to obtain $Z^2\le B_N+2A_NZ$.
Hence
\[
 Z\le A_N+\sqrt{A_N^2+B_N}\le2A_N+\sqrt{B_N}.
\]
Use this bound in \eqref{eq:prefix-energy-bound} with $k=N$ to
control the two accumulated nonnegative terms. This proves
\eqref{eq:coupled-stability}. The argument is an algebraic maximum
estimate and does not introduce a time-step condition through a
discrete Gronwall denominator.
\end{proof}

For exact ambient time averages,
$\norm{\ell_f^n}_{U'}\le C\norm{f^n}_{L^2(\Omega)}$ and Jensen's
inequality bounds its squared time sum by
$C\norm f_{L^2(0,T;L^2(\Omega))}^2$.
Similarly $A_N$ is bounded by the $L^1$-in-time rigid dual-mass norm
of the external body load. In particular, the prescribed data and
positive excess inertias give a uniform bound for
$\max_n(|V_h^n|+|\omega_h^n|)$, and hence for the speed of the pose
reconstruction in \eqref{eq:pose-update}.

\begin{corollary}[Physical constraint defects]
\label{cor:coupled-defects}
Suppose the data bounds in Theorem~\ref{thm:coupled-energy} are
uniform over a sequence of admissible computations. Then
\begin{align}
 \left(\sum_n\tau_n
  \norm{u_h^n-\mathcal R_{q_n}\xi_h^n}_{L^2(B(q_n))}^2\right)^{1/2}
      &\le C(\bar\eps+\bar\kappa),\label{eq:integrated-volume-defect}\\
 \left(\sum_n\tau_n
  \norm{\gamma_{q_n}u_h^n-\mathcal R_{q_n}\xi_h^n}
                                  _{L^2(\Gamma(q_n))}^2\right)^{1/2}
      &\le C(\sqrt{\bar\eps}+\sqrt{\bar\ell}).
       \label{eq:integrated-surface-defect}
\end{align}
Here bars denote the maxima of the indicated widths over the run.
The surrogate-to-physical kinetic-energy discrepancy in
\eqref{eq:energy-discrepancy} tends to zero in the weighted $L^1$
time sum as $\bar\eps+\bar\kappa\to0$.
\end{corollary}
\begin{proof}
The stability bound controls $u_h$ in the weighted $L^2(U)$ norm.
It also controls $\xi_h$ uniformly by strict positivity of $m_e,I_e$.
Thus $\sum_n\tau_n\norm{X_h^n}_{\mathbb V}^2$ is bounded.
Apply Lemma~\ref{lem:volume-surface-defect} and
Proposition~\ref{prop:surrogate-physical-energy}.
\end{proof}

\begin{corollary}[Defects relative to the actual interpolated motion]
\label{cor:path-defects}
Under the uniform bounds of Corollary~\ref{cor:coupled-defects}, suppose
also that the piecewise affine pose path remains in the fixed
admissible configuration family. For $t\in(t_{n-1},t_n]$, define
\[
 U_h(t)=u_h^n,\qquad
 b_h^{\rm path}(t,x)=V_h^{n-1}
          +\omega_h^{n-1}J(x-c_h(t)).
\]
The latter is the material velocity of the reconstructed body, because
$\dot q_h=(V_h^{n-1},\omega_h^{n-1})$. Then
\begin{align}
 \left(\int_0^T
   \norm{U_h-b_h^{\rm path}}_{L^2(B(q_h(t)))}^2\,dt\right)^{1/2}
    &\le C(\bar\eps+\bar\kappa+\sqrt{\tau_{\max}}),
       \label{eq:path-volume-defect}\\
 \left(\int_0^T
   \norm{\gamma_{q_h(t)}U_h-b_h^{\rm path}}
                          _{L^2(\Gamma(q_h(t)))}^2\,dt\right)^{1/2}
    &\le C(\sqrt{\bar\eps}+\sqrt{\bar\ell}
                               +\sqrt{\tau_{\max}}).
       \label{eq:path-surface-defect}
\end{align}
The constants may depend on the uniform data bound and the fixed
admissible family, but not on the mesh history. The nodal defects in
\eqref{eq:integrated-volume-defect}--\eqref{eq:integrated-surface-defect}
use the newly solved velocity $\xi_h^n$; the present bounds instead
use the actual velocity of the affine pose path.
\end{corollary}
\begin{proof}
Let $w_n=u_h^n-L_{h,q_n}\xi_h^n$. The uniform mass bound controls
all body velocities and therefore the speed of $q_h$. If $R_{t,n}$
is the exact rigid map from $B(q_n)$ to $B(q_h(t))$, its displacement
and rotational change on bounded sets are at most $C\tau_n$.
Zero extension of $w_n$ and integration along this rigid map give
\[
 \|Ew_n\circ R_{t,n}-Ew_n\|_{L^2(\R^2)}
       \le C\tau_n\|w_n\|_U.
\]
The corresponding $H^1$ norm is bounded by $C\|w_n\|_U$.
A uniform multiplicative trace estimate therefore bounds the trace
difference on $\Gamma(q_n)$ by
$C\sqrt{\tau_n}\|w_n\|_U$, exactly as in the moving-trace argument
of Part~II \citep{partii2026}. The rigid map preserves volume and
arclength. Combining these shift estimates with the current volume
and surface defects bounds $w_n$ on the interpolated body by
$C(\eps_n+\kappa_n+\tau_n)\|X_h^n\|_{\mathbb V}$, and its
trace by
$C(\sqrt{\eps_n}+\sqrt{\ell_n}+\sqrt{\tau_n})
\|X_h^n\|_{\mathbb V}$.

The common lift reproduces its rigid affine field on every body in
the admissible family, including the intermediate body. At the same
physical point its difference from the path velocity obeys
\[
 |L_{h,q_n}\xi_h^n-b_h^{\rm path}(t)|
       \le C|\xi_h^n-\xi_h^{n-1}|+C\tau_n
 \quad\text{on }B(q_h(t))\cup\Gamma(q_h(t)).
\]
Indeed, the first term accounts for the change of rigid velocity and
the second for $|c_n-c_h(t)|\le C\tau_n$; all coefficients and body
diameters are uniformly bounded. The additional lag contribution is
controlled by the full joint jumps in the energy identity:
\[
 \sum_n\tau_n|\xi_h^n-\xi_h^{n-1}|^2
   \le C\tau_{\max}\sum_n
                  \|X_h^n-X_h^{n-1}\|_M^2\le C\tau_{\max}.
\]
Integrate over each interval, sum, and use
$\sum_n\tau_n\|X_h^n\|_{\mathbb V}^2\le C$.
The terms of order $\tau_{\max}$ are bounded by a constant depending
on $T$ times $\sqrt{\tau_{\max}}$. This proves both assertions.
\end{proof}

The discrete dissipation is $2\mu\int_\Omega|D(u_h)|^2$.
Interior strain can be nonzero at a finite resolution, as can the
physical surface slip. The energy law alone does not prove that this
interior strain vanishes; that conclusion uses the strong velocity
convergence established subsequently. No physical torque is inferred
from a raw discrete surface multiplier.

\section{Closing the fluid, rigid-velocity, and configuration errors}
\label{sec:convergence}

The theorem is conditional on a sufficiently regular physical solution,
not on convergence of numerical forces or trajectories. Geometry is
an unknown of the discrete scheme. The comparison below is constructed
on that computed geometry, and its discrepancy from the exact geometry
is estimated together with the velocity error.
The comparison and residual strategy has precedents in coupled
geometry analyses \citep{legendre2008,vonwahlrichter2023} and
changing-space Stokes estimates \citep{brenner2014}. The constructions
and bounds below specify the regularized volume and surface
consistency terms and the retained-coarse transfer argument needed
for the present method.

\subsection{Explicit assumptions on the exact branch and loads}
Assume that \eqref{eq:physical-stokes}--\eqref{eq:newton} has a
solution on $[0,T]$ with positive wall clearance, and extend its
velocity rigidly inside the body. We assume
\begin{equation}\label{eq:coupled-strong-regularity}
 \begin{gathered}
 u\in H^1(0,T;L^2(\Omega)^2),\qquad X(t)\in\mathbb K(q(t)),
 \qquad \xi\in H^1(0,T;\R^3),\\
 M_0:=\esssup_t\left(\|u(t)\|_{W^{4,\infty}(B(q(t)))}
                  +\|u(t)\|_{W^{4,\infty}(F(q(t)))}\right)<\infty,\\
 M_1(t):=\|u_t(t)\|_{W^{3,\infty}(B(q(t)))}
                  +\|u_t(t)\|_{W^{3,\infty}(F(q(t)))}
                   \in L^2(0,T).
 \end{gathered}
\end{equation}
The time derivative is Eulerian and may have different side traces.
The extra spatial derivative compared with Part~II is used when
differentiating the configuration alignment: that derivative contains
$\nabla u$ multiplied by the speed of the alignment map.
Assume also
\begin{equation}\label{eq:coupled-load-reaction-regularity}
 \begin{gathered}
 f\in L^2(0,T;W^{1,\infty}(\Omega)^2),\qquad
 F_e,T_e\in L^2(0,T),\\
 \Lambda_B^2:=\int_0^T\|\lambda_B(t)\|_{L^2(B(q(t)))}^2dt<\infty,
 \qquad
 \Lambda_\Gamma^2:=\int_0^T
        \|\lambda_\Gamma(t)\|_{L^2(\Gamma(q(t)))}^2dt<\infty.
 \end{gathered}
\end{equation}
Here $F_e$ is vector valued. The volume reaction in
\eqref{eq:reaction-representatives} already has this regularity under
\eqref{eq:coupled-strong-regularity}. The surface-traction bound is
a separate assumption on the exact solution. A mere ambient
$L^2_tU'$ force would not justify the Lipschitz-in-configuration
load estimate below; the stated spatial extension assumption is used.

The primary load choice is the exact ambient time average in
\eqref{eq:discrete-load}. More generally, let a bar denote each
ambient time average and define the data error before computing the
trajectory by
\begin{equation}\label{eq:coupled-load-consistency}
 E_L^2=\sum_n\tau_n\left(
       \|f^n-\bar f^{\,n}\|_{L^2(\Omega)}^2
       +|F_e^n-\bar F_e^{\,n}|^2
       +|T_e^n-\bar T_e^{\,n}|^2\right).
\end{equation}
If $\overline{\mathcal L}_n$ is the exact-average functional evaluated
on $F(q_n)$, Lemma~\ref{lem:joint-coercivity} and Poincare's inequality
bound the squared time sum of
$\sup_{Y_h\ne0}|\mathcal L^n(Y_h)-\overline{\mathcal L}_n(Y_h)|/
\|v_h\|_U$ by $CE_L^2$, uniformly on every admissible prefix.
The data error is thus independent of the unknown computed geometry.
Bounded $E_L$ also implies the uniform data bounds used in
Theorem~\ref{thm:coupled-energy}. Exact time averages have $E_L=0$.
Endpoint loads are also covered: if
$f\in H^1(0,T;L^2(\Omega)^2)$ and $F_e,T_e\in H^1(0,T)$, then
the choices $f^n=f(t_n)$, $F_e^n=F_e(t_n)$, and $T_e^n=T_e(t_n)$
give
\[
 E_L\le C\tau_{\max}
       (\|f_t\|_{L^2_tL^2_x}+\|F_e'\|_{L^2_t}+\|T_e'\|_{L^2_t}).
\]
This follows from the fundamental theorem of calculus, Jensen's
inequality, and Lemma~\ref{lem:joint-coercivity}; the fluid integral
in both compared loads is on the same current domain $F(q_n)$.
Write
\begin{equation}\label{eq:coupled-resolution}
 r_h^2=h+\bar\eps+\bar\ell+\bar\kappa^2+\tau_{\max}+E_L^2,
 \qquad \tau_{\max}=\max_n\tau_n.
\end{equation}
All constants below may depend on the exact branch and the fixed
physical parameters, including the strictly positive excess inertias,
but not on a refinement history or on inverse regularization widths.

\subsection{The mapped identity on all ambient tests}
On an admissible prefix of the computation, align the exact pose to
the piecewise affine computed pose using Lemma~\ref{lem:alignment}:
\begin{equation}\label{eq:computed-alignment}
 \begin{gathered}
 \Psi(t)=\Psi(q(t),q_h(t)),\quad
 O(t)=Q(\theta_h(t)-\theta(t)),\quad A=D\Psi,\\
 \widetilde u=\mathcal T_\Psi u,
 \qquad \widetilde\xi=(OV,\omega),
 \qquad \widetilde X=(\widetilde u,\widetilde\xi),\quad
 d(t)=|q_h(t)-q(t)|.
 \end{gathered}
\end{equation}
The norms used for poses are equivalent finite-dimensional norms.
The comparison belongs to $\mathbb K(q_h(t))$, but its rigid velocity
is not the speed of $q_h$. This distinction is retained in the
following calculation.

\begin{lemma}[An explicit geometric commutator]
\label{lem:mapped-coupled-identity}
For every $Y=(v,W,\eta)\in\mathbb V$, the mapped state satisfies
\begin{equation}\label{eq:mapped-full-identity}
 \begin{split}
 (\partial_t\widetilde X,Y)_M+a(\widetilde u,v)
       +\mathcal G(\omega;\widetilde X,Y)
 &+\int_{B(q_h)}\widetilde\lambda_B
                   \cdot(v-\mathcal R_{q_h}\zeta)\,dx\\
 &+\int_{\Gamma(q_h)}\widetilde\lambda_\Gamma
                   \cdot(\gamma_{q_h}v-\mathcal R_{q_h}\zeta)\,ds\\
 &=\mathcal L(t,q_h;Y)+\mathcal E(t;Y),
 \end{split}
\end{equation}
where $\zeta=(W,\eta)$ and the two reactions are rigid pushforwards
of the exact reactions. Their respective $L^2$ norms are unchanged.
There is a known $a_*(t)\in L^2(0,T)$, independent of the numerical
errors, such that
\begin{equation}\label{eq:geometric-residual-bound}
 |\mathcal E(t;Y)|
 \le C\bigl(a_*(t)d(t)+|q_h'(t)-q'(t)|\bigr)
                       \|Y\|_{\mathbb V}.
\end{equation}
One may take a constant multiple of
$1+\|u_t(t)\|_0+\|f(t)\|_{W^{1,\infty}}+|F_e(t)|$ for $a_*$.
\end{lemma}
\begin{proof}
In \eqref{eq:full-reaction}, use the inverse Piola fluid test
$(\mathcal T_\Psi^{-1}v)(x)=A(x)^{-1}v(\Psi(x))$ and rigid test
$(O^{\mathsf T}W,\eta)$. These are admissible ambient tests;
they need not satisfy any exact or regularized rigidity constraint.
On the body and its boundary $A=O$, and $\Psi$ is a rigid map.
The test mismatch therefore becomes
$O^{\mathsf T}(v-\mathcal R_{q_h}\zeta)\circ\Psi$.
Since area and arclength are preserved, both reaction integrals
transform exactly, with
$\widetilde\lambda\circ\Psi=O\lambda$. There is no difference of
two regularized kernels in this calculation.

Put $z=\Psi_t\circ\Psi^{-1}$. Differentiating the Piola formula
at a fixed physical point gives the exact fluid identity
\begin{equation}\label{eq:piola-time-commutator}
 \widetilde u_t-
       (A^{-\mathsf T}u_t)\circ\Psi^{-1}
 =\bigl((A-A^{-\mathsf T})u_t+A_tu\bigr)\circ\Psi^{-1}
       -\nabla\widetilde u\,z.
\end{equation}
The first term is bounded in $L^2$ by $Cd\|u_t\|_0$.
The others are bounded by
$C(d+|q_h'-q'|)\|u\|_{H^1}$, by
\eqref{eq:alignment-estimates}--\eqref{eq:alignment-time}.
For the body mass, $(OV)_t=OV_t+O_tV$, and
$O_t=(\theta_h'-\omega)JO$.
The transformed excess-mass term thus differs by
$m_e(O_tV)\cdot W$, which has the same bound.
The angular mass term is unchanged. The gyroscopic term transforms
without a remainder because $OJ=JO$:
\[
 (JV)\cdot O^{\mathsf T}W=(JOV)\cdot W.
\]
In particular, the interior acceleration is not replaced by the
acceleration of a body moving with $\widetilde\xi$. Directly there,
\begin{equation}\label{eq:mapped-interior-mismatch}
 \partial_t\widetilde b-O\partial_tb\circ\Psi^{-1}
       =O_tV-\omega J(c_h'-OV).
\end{equation}
This is part of \eqref{eq:piola-time-commutator}, and is controlled
by the pose and pose-speed errors; it has not been omitted.

For the viscous form, change variables using $\det A=1$ and
differentiate $Av$ and $A^{-1}v\circ\Psi$. Each difference from
the identity-map expression contains either $A-I$, $A^{-1}-I$,
or $D A$. Their $L^\infty$ norms are $O(d)$. Poincare's inequality
therefore gives
\[
 |a(\mathcal T_\Psi u,v)-a(u,\mathcal T_\Psi^{-1}v)|
       \le Cd\|u\|_{H^1}\|v\|_{H^1}.
\]
This also follows componentwise for the symmetric-gradient form;
no assumption of a global $H^2$ velocity is needed for this bound.

The transformed fluid load is integrated on precisely $F(q_h)$,
with density $(A^{-\mathsf T}f)\circ\Psi^{-1}$. Its difference
from $f$ is bounded in $L^2$ by $Cd\|f\|_{W^{1,\infty}}$.
The transformed body force is $OF_e$, whose difference from $F_e$
is at most $Cd|F_e|$; the torque is unchanged. Combining these
identities proves \eqref{eq:mapped-full-identity} and
\eqref{eq:geometric-residual-bound}. In particular no convergence
or bounded inverse estimate for a discrete multiplier was used.
\end{proof}

The numerical speed is uniformly bounded by
Theorem~\ref{thm:coupled-energy}. On a sufficiently close admissible
prefix, the preceding alignment consequently has bounded derivatives
independent of all resolutions. Formula
\eqref{eq:piola-time-commutator}, the side regularity in
\eqref{eq:coupled-strong-regularity}, and the chain rule show that
$\widetilde u$ is piecewise uniformly $W^{3,\infty}$ and its
Eulerian derivative is piecewise $W^{3,\infty}$ in $L^2_t$.
The fourth spatial derivative of $u$ is used here in
$\nabla\widetilde u\,z$. Moreover,
$\widetilde\xi\in H^1_t$ with a uniform bound, since its derivative
uses $\xi'$ and $\theta_h'-\omega$, not a derivative of the numerical
velocity. Lemma~\ref{lem:joint-recovery} therefore constructs
\begin{equation}\label{eq:joint-comparison}
 Z_h(t)=(z_h(t),\widetilde\xi(t)),\quad
 H_h(t)=\widetilde X(t)-Z_h(t)=(\eta_h(t),0,0),
 \quad Z_h(t_n)\in\mathbb K_h^n,
\end{equation}
with the uniform estimates \eqref{eq:joint-recovery-estimate}.
No numerical acceleration bound enters their constants.

\subsection{Consistency on the current joint space}
Let $\overline{b}^{,n}=\tau_n^{-1}\int_{t_{n-1}}^{t_n}b(s)\,ds$.
The following estimates compare the time-averaged identity
\eqref{eq:mapped-full-identity} with the current geometry and the
lagged gyroscopic coefficient.

\begin{lemma}[Current-geometry residual bounds]
\label{lem:joint-time-residuals}
On every sufficiently close admissible prefix there exist nonnegative
$k_n,s_n$, independent of any desired trajectory-convergence assertion,
such that
\begin{equation}\label{eq:residual-sums}
 \sum_n\tau_n k_n\le C,\qquad
 \sum_n\tau_n s_n^2\le Cr_h^2.
\end{equation}
For
$e^n=X_h^n-Z_h(t_n)$, $E_n=\|e^n\|_M^2$,
and $P_n=|q_n-q(t_n)|^2$, subtraction of the comparison gives
\begin{equation}\label{eq:joint-error-equation}
 \left(\frac{e^n-P_M^ne^{n-1}}{\tau_n},Y_h\right)_M
  +a(e_u^n,v_h)+\mathcal G(\omega_h^{n-1};e^n,Y_h)
       =\mathcal R_n(Y_h),
\end{equation}
where, for all $Y_h=(v_h,\zeta)\in\mathbb K_h^n$,
\begin{equation}\label{eq:joint-residual-closure}
 |\mathcal R_n(Y_h)|
       \le C\bigl(\sqrt{k_n}\sqrt{E_{n-1}+P_{n-1}}+s_n\bigr)
                         \|v_h\|_U.
\end{equation}
\end{lemma}
\begin{proof}
Orthogonality removes the current projection inside a current test,
including for the previous comparison $Z_h(t_{n-1})$. Thus its tested
time difference is the ordinary difference of $Z_h$, with no
mesh-change term. The exact residual is the sum of:
the load difference; the averaged two reaction integrals;
$-\overline{\mathcal E}^{,n}$;
$(\overline{\partial_tH_h}^{,n},Y_h)_M$;
$a(\eta_h(t_n),v_h)$;
$-a(\widetilde u(t_n)-\overline{\widetilde u}^{,n},v_h)$;
and the gyroscopic difference
\begin{equation}\label{eq:gyro-residual}
 \overline{\mathcal G(\omega;\widetilde X,Y_h)}^{,n}
       -\mathcal G(\omega_h^{n-1};\widetilde X(t_n),Y_h).
\end{equation}
Here the averaged load in the mapped equation uses $q_h(s)$, whereas
the discrete load uses $q_n$.

We bound these terms explicitly. The configuration speed is uniformly
bounded. A rigid shift over one interval has displacement $O(\tau_n)$.
The $L^2$ translation estimate for $H^1$ fields on a body gives
\begin{equation}\label{eq:shifted-volume-defect}
 \|v_h-\mathcal R_{q_h(s)}\zeta\|_{L^2(B(q_h(s)))}
 \le C(\eps_n+\kappa_n+\tau_n)\|Y_h\|_{\mathbb V}.
\end{equation}
Indeed, pull the integral back by the rigid map from $B(q_n)$:
the difference of the pulled field and $v_h$ is bounded by
$C\tau_n\|v_h\|_{H^1}$ by integration along the rigid path, and
the difference of the two affine rigid test fields is
$C\tau_n|\zeta|$. The remaining term is
\eqref{eq:volume-defect}. The analogous surface estimate is
\begin{equation}\label{eq:shifted-surface-defect}
 \|\gamma_{q_h(s)}v_h-\mathcal R_{q_h(s)}\zeta\|_{L^2(\Gamma(q_h(s)))}
 \le C(\sqrt{\eps_n}+\sqrt{\ell_n}+\sqrt{\tau_n})
                              \|Y_h\|_{\mathbb V}.
\end{equation}
For the shifted trace, integration on normal fibers gives a
$C\sqrt{\tau_n}\|v_h\|_{H^1}$ bound, and the tangential change of
parametrization is controlled by its $H^{1/2}$ trace seminorm.
Equivalently one may use the rigid-pullback trace estimate proved in
Part~II \citep{partii2026}. The normal and tangential maps have uniform
Jacobians on this admissible family. Applying
\eqref{eq:surface-defect} proves \eqref{eq:shifted-surface-defect}.
Pairing with the two mapped reactions and Jensen's inequality gives
total squared residual at most
\[
 C(\bar\eps+\bar\kappa+\tau_{\max})^2\Lambda_B^2
 +C(\bar\eps+\bar\ell+\tau_{\max})\Lambda_\Gamma^2.
\]
Thus time averaging never replaces a reaction on one configuration
by a reaction on another without a displacement estimate.

The symmetric difference of $F(q_h(s))$ and $F(q_n)$ has area
$O(\tau_n)$. Therefore the current-domain load discrepancy is at
most $C\sqrt{\tau_n}\|f(s)\|_{L^\infty}\|v_h\|_0$.
Its squared time sum is bounded by
$C\tau_{\max}\|f\|_{L^2_tL^\infty_x}^2$, in addition to $E_L^2$.
The comparison derivative and spatial errors contribute at most
$C\delta$ to that sum by \eqref{eq:joint-recovery-estimate}.
For the viscous endpoint/average term, the swept-strip proof of
Part~II gives
\[
 \|\widetilde u(t)-\widetilde u(s)\|_U
 \le C\sqrt{|t-s|}+C\int_s^t
       \|\widetilde u_r\|_{W^{3,\infty}(B(q_h(r)))\oplus
                                  W^{3,\infty}(F(q_h(r)))}\,dr.
\]
The strip has area $O(|t-s|)$ and gradients are bounded; away from it,
integrate the side derivative. Jensen's inequality then gives a
squared time sum bounded by $C\tau_{\max}$.

To close the geometric residual rather than assume it small, on
$s\in[t_{n-1},t_n]$ use
\begin{align}
 d(s)&\le\sqrt{P_{n-1}}+C\tau_n,\nonumber\\
 |q_h'(s)-q'(s)|
 &\le C\sqrt{E_{n-1}}+C\sqrt{P_{n-1}}
                    +|\xi(s)-\xi(t_{n-1})|.
                    \label{eq:pose-speed-error}
\end{align}
The second line uses
$\widetilde\xi(t_{n-1})=(O(t_{n-1})V(t_{n-1}),\omega(t_{n-1}))$
and $q_h'=\xi_h^{n-1}$. It does not use a derivative of $\xi_h$.
Equations \eqref{eq:geometric-residual-bound} and
\eqref{eq:pose-speed-error} imply the past-error contribution in
\eqref{eq:joint-residual-closure} with
$k_n=C(1+\overline{a_*^2}^{,n})$.
The remaining terms have squared time sum
$C\tau_{\max}^2(\|a_*\|_{L^2}^2+\|\xi'\|_{L^2}^2)$.

Finally, split \eqref{eq:gyro-residual} at
$\mathcal G(\omega(t_n);\widetilde X(t_n),Y_h)$.
Its time-variation part has squared time sum $C\tau_{\max}^2$
because $\omega$ and $\widetilde\xi$ have uniform $H^1_t$ bounds.
The remaining coefficient obeys
\[
 |\omega(t_n)-\omega_h^{n-1}|
 \le C\sqrt{E_{n-1}}+|\omega(t_n)-\omega(t_{n-1})|.
\]
The last term again contributes at most
$C\tau_{\max}^2\|\omega'\|_{L^2}^2$ to the squared time sum.
Throughout, Lemma~\ref{lem:joint-coercivity} replaces
$\|Y_h\|_{\mathbb V}$ by $C\|v_h\|_U$ for small $\bar\kappa$.
Collecting the displayed bounds proves
\eqref{eq:residual-sums}--\eqref{eq:joint-residual-closure}.
\end{proof}

\subsection{The coupled recursion and its consequence}
\begin{theorem}[Conditional convergence with an unknown trajectory]
\label{thm:fluid-driven-convergence}
Assume \eqref{eq:excess-inertia}, the stated body and partition
regularity, and \eqref{eq:coupled-strong-regularity}--
\eqref{eq:coupled-load-reaction-regularity}. Initialize with the exact
pose $q_0=q(0)$ and $X_h^0=P_M^0X(0)$.
For all sufficiently small $r_h$, the numerical configurations remain
in a collision-free neighborhood of the exact branch through time
$T$, and the scheme is defined there. One has
\begin{equation}\label{eq:coupled-convergence-aligned}
 \begin{split}
 \max_n\bigl(&|q_n-q(t_n)|+|\xi_h^n-\xi(t_n)|
                   +\|u_h^n-u(t_n)\|_0\bigr)\\
 &+\left(\sum_n\tau_n
            \|u_h^n-\mathcal T_{\Psi(t_n)}u(t_n)\|_U^2\right)^{1/2}
       \le Cr_h.
 \end{split}
\end{equation}
The same-point physical energy seminorm satisfies the generally
weaker estimate
\begin{equation}\label{eq:coupled-convergence-physical}
 \left(\sum_n\tau_n\|u_h^n-u(t_n)\|_U^2\right)^{1/2}
       \le C(r_h+\sqrt{r_h}).
\end{equation}
In particular it converges strongly. No ratio between the time step,
mesh size, and regularization widths is required, and there is no
factor counting enrichment changes. The theorem gives no multiplier
or force convergence estimate.
\end{theorem}
\begin{proof}
Test \eqref{eq:joint-error-equation} by $e^n$. Its skew term is
zero. Projection orthogonality and polarization give
\[
 E_n-E_{n-1}+\|e^n-e^{n-1}\|_M^2
                  +2\mu\tau_n\|e_u^n\|_U^2
       =2\tau_n\mathcal R_n(e^n).
\]
Use \eqref{eq:joint-residual-closure} and Young's inequality to absorb
one viscous term. After changing constants,
\begin{equation}\label{eq:velocity-error-recursion}
 E_n-E_{n-1}+\|e^n-e^{n-1}\|_M^2
               +\mu\tau_n\|e_u^n\|_U^2
       \le C\tau_n k_n(E_{n-1}+P_{n-1})+C\tau_n s_n^2.
\end{equation}
All error terms on the right are from the previous step.
In particular the lagged gyroscopic coefficient leaves no current
error term: $\mathcal G(\omega_h^{n-1};e^n,e^n)=0$.

The exact kinematic truncation defect is
\[
 r_q^n=q(t_n)-q(t_{n-1})-\tau_n\xi(t_{n-1}),\qquad
 \sum_n\frac{|r_q^n|^2}{\tau_n}
      \le \tau_{\max}^2\|\xi'\|_{L^2(0,T)}^2.
\]
Subtracting the exact pose increment from \eqref{eq:pose-update}
and using
$|\xi_h^{n-1}-\xi(t_{n-1})|
\le C\sqrt{E_{n-1}}+C\sqrt{P_{n-1}}$
gives, for $\tau_n\le1$,
\begin{equation}\label{eq:pose-error-recursion}
 P_n\le(1+C\tau_n)P_{n-1}+C\tau_n E_{n-1}
                           +C\tau_n^{-1}|r_q^n|^2.
\end{equation}
This is simply Young's inequality applied to the pose increment;
it does not assume that the computed path is already convergent.

Set $A_n=E_n+P_n$ and enlarge $k_n$ by a fixed constant if needed.
Combining the two recursions yields
\begin{equation}\label{eq:closed-error-recursion}
 A_n+\|e^n-e^{n-1}\|_M^2+\mu\tau_n\|e_u^n\|_U^2
 \le (1+C\tau_n k_n)A_{n-1}
       +C\tau_n s_n^2+C\tau_n^{-1}|r_q^n|^2.
\end{equation}
Iteration uses
$\prod_j(1+C\tau_jk_j)\le\exp(C\sum_j\tau_jk_j)$.
The sum in the exponent is uniformly bounded by
\eqref{eq:residual-sums}, even though its individual coefficients
need not be uniformly bounded. Applying the same argument after
adding the accumulated nonnegative increment and viscous terms gives
\begin{equation}\label{eq:joint-error-closed}
 \max_n A_n+\sum_n\|e^n-e^{n-1}\|_M^2
                    +\mu\sum_n\tau_n\|e_u^n\|_U^2
       \le C(A_0+r_h^2).
\end{equation}
At initialization the poses agree and $\Psi(0)=\mathrm{id}$.
Since $Z_h(0)\in\mathbb K_h^0$,
$e^0=P_M^0(X(0)-Z_h(0))$.
The best-approximation property and the recovery bound therefore
give $A_0\le C\delta^3\le Cr_h^2$.

The argument has so far been made on a sufficiently close admissible
prefix, to justify the alignment. Choose two nested pose
neighborhoods of the exact branch, with positive clearance on the
larger one. The energy bound supplies a fixed bound for each
numerical pose increment. For small $\tau_{\max}$, a first exit
from the smaller neighborhood still lies in the larger one.
All preceding constants are uniform there, so
\eqref{eq:joint-error-closed} makes the pose error smaller than half
the exit threshold when $r_h$ is sufficiently small, a contradiction.
This continuation argument extends the estimate through $T$ and
proves that the linear solve always uses an admissible geometry.
Its smallness threshold depends on the exact collision-free branch,
not on a ratio of numerical parameters.

The recovery bound now gives the aligned fluid energy estimate.
The rigid error satisfies
$|\xi_h^n-\xi(t_n)|\le C\|e^n\|_M+C\sqrt{P_n}$.
Lemma~\ref{lem:alignment-physical-norms} gives the same-point bulk
$L^2$ estimate, proving \eqref{eq:coupled-convergence-aligned}.
Its $U$ estimate gives
\[
 \left(\sum_n\tau_n
       \|\mathcal T_{\Psi(t_n)}u(t_n)-u(t_n)\|_U^2\right)^{1/2}
       \le C\bigl(\max_n|q_n-q(t_n)|\bigr)^{1/2},
\]
which proves \eqref{eq:coupled-convergence-physical}.
\end{proof}

\begin{corollary}[Recovery of physical interior inertia and dissipation]
\label{cor:physical-interior-limit}
Under Theorem~\ref{thm:fluid-driven-convergence},
\[
 \max_n\|u_h^n-\mathcal R_{q_n}\xi_h^n\|_{L^2(B(q_n))}
      \le Cr_h,\qquad
 \sum_n\tau_n\|D(u_h^n)\|_{L^2(B(q_n))}^2\le Cr_h^2.
\]
The nodal surrogate-to-physical kinetic-energy difference is at most
$Cr_h$ uniformly in time.
\end{corollary}
\begin{proof}
The aligned exact velocity equals
$\mathcal R_{q_n}\widetilde\xi(t_n)$ in $B(q_n)$ and has zero
strain there. The mass error and recovery bounds control the first
displayed difference, including
$|\xi_h^n-\widetilde\xi(t_n)|$; the aligned energy estimate controls
the interior strain. Finally apply the factorization
\eqref{eq:energy-discrepancy} and the uniform discrete mass bound.
Unlike the time-integrated statement obtained from constraints alone,
this nodal assertion uses the convergence theorem.
\end{proof}

\begin{corollary}[Vanishing joint transfer losses]
\label{cor:joint-transfer-loss}
Under Theorem~\ref{thm:fluid-driven-convergence},
\begin{equation}\label{eq:vanishing-joint-transfer}
 \begin{split}
 \sum_n\bigl(&\|X_h^n-P_M^nX_h^{n-1}\|_M^2
             +\|(I-P_M^n)X_h^{n-1}\|_M^2\bigr)\\
 &=\sum_n\|X_h^n-X_h^{n-1}\|_M^2\le Cr_h^2.
 \end{split}
\end{equation}
Thus neither the accumulated transfer loss nor the accumulated
implicit-step increment loss survives the convergence limit.
\end{corollary}
\begin{proof}
The increment term retained in \eqref{eq:joint-error-closed}
controls $\sum_n\|e^n-e^{n-1}\|_M^2$ by $Cr_h^2$.
The mapped state has a uniform $H^1_t\mathbb H$ bound, and
\eqref{eq:joint-recovery-estimate} gives the same bound for $Z_h$.
Consequently
\[
 \sum_n\|Z_h(t_n)-Z_h(t_{n-1})\|_M^2
       \le\tau_{\max}\|\partial_tZ_h\|_{L^2_tM}^2
       \le C\tau_{\max}.
\]
Use $X_h^n=e^n+Z_h(t_n)$ and $\tau_{\max}\le r_h^2$.
The equality is the orthogonal splitting
\eqref{eq:coupled-loss-splitting}. No bound on the number of
changes of the joint constraint space is used.
\end{proof}

For the piecewise constant velocity reconstruction and the piecewise
affine pose, the same convergence conclusions hold on $[0,T]$.
The exact velocity is $H^1_tL^2_x$, and the swept-strip argument gives
its $U$ time modulus of order $\sqrt{|t-s|}$ plus the integral of
its side time-derivative norm. These add at most $C\sqrt{\tau_{\max}}$
to the displayed bounds. Thus the theorem includes strong convergence
of the physical Eulerian velocity in $L^2(0,T;H^1(\Omega)^2)$.
If an additional global $L^\infty_tH^2_x$ bound is available, the
second alignment bound is Lipschitz in the pose, and the physical
energy rate improves to $Cr_h$. Without that extra regularity,
claiming the aligned rate for the same-point $H^1$ error would ignore
the displaced jump in the velocity gradient.

\section{Minimal verification with an unknown body trajectory}
\label{sec:numerics}
\newcommand{\NumEnergyResidual}{2.13\times10^{-13}}
\newcommand{\NumStepEnergyResidual}{1.15\times10^{-14}}
\newcommand{\NumGyroWork}{1.05\times10^{-19}}
\newcommand{\NumConstraintResidual}{4.39\times10^{-15}}
\newcommand{\NumLiftResidual}{5.94\times10^{-14}}
\newcommand{\NumProjectionResidual}{2.78\times10^{-17}}
\newcommand{\NumPoseResidual}{5.55\times10^{-17}}
\newcommand{\NumQuadFluidDifference}{5.90\times10^{-5}}
\newcommand{\NumFeedbackPosition}{1.37\times10^{-3}}
\newcommand{\NumFeedbackAngularVelocity}{1.58\times10^{-1}}
\newcommand{\NumDiagnosticQuadChange}{3.02\times10^{-4}}
\newcommand{\NumEnergyGap}{1.59\times10^{-6}}
\newcommand{\NumUnforcedInitialEnergy}{4.23\times10^{-1}}
\newcommand{\NumUnforcedFinalEnergy}{3.80\times10^{-5}}
\newcommand{\NumInitialBodyError}{1.10\times10^{-3}}

The computations test the coupled implementation, the energy identity,
and the response of a freely computed rigid body. They are deliberately
small manufactured-solution tests in the sense of
\citet{salari2000}; they do not constitute an asymptotic-rate study or a
validation against experimental fluid--structure data. In particular,
the reference trajectory below is never assigned during time stepping.
All poses after initialization are obtained from the preceding computed
body velocity through \eqref{eq:pose-update}.

\subsection{A continuous Stokes--Newton manufactured solution}
The reference body is an ellipse with semiaxes
$a=0.19$ and $b=0.115$, in $\Omega=(0,1)^2$.
Set $T=0.5$, $\rho_f=1$, $\rho_s=4$, and $\mu=0.1$.
The homogeneous solid has
\[
 m_s=4\pi ab,\qquad I_s=\pi ab(a^2+b^2),\qquad
 m_e=3\pi ab,\qquad I_e=\frac{3\pi ab(a^2+b^2)}4.
\]
Thus $m_e\simeq0.2059314$ and $I_e\simeq0.002539392$ are
strictly positive. For constructing continuous data and measuring
errors, choose
\begin{equation}\label{eq:num-reference-motion}
 \begin{aligned}
 c_*(t)&=(0.5+0.04\sin(2t),\;0.5+0.03\sin(3t)),\\
 V_*(t)&=(0.08\cos(2t),\;0.09\cos(3t)),\\
 \theta_*(t)&=0.6\sin(2t),\qquad
 \omega_*(t)=1.2\cos(2t).
 \end{aligned}
\end{equation}
A star denotes the reference solution, not an input to the numerical
pose update. With $z=Q(\theta_*)^{\mathsf T}(x-c_*)$, define
\[
 \phi(t,x)=z_1^2/a^2+z_2^2/b^2-1,\qquad
 W(x)=x_1^2(1-x_1)^2x_2^2(1-x_2)^2,\qquad
 \alpha(t)=0.3+0.2\sin(2t).
\]
We use $\curl\psi=(\partial_2\psi,-\partial_1\psi)$ and set
\begin{equation}\label{eq:num-exact-velocity}
 u_*(t,x)=g_*(t,x)+\curl\{\alpha(t)W(x)[\phi(t,x)]_+^2\},
 \qquad p_*=0.
\end{equation}
The fixed-cutoff rigid lift is
\[
 \begin{gathered}
 g_* =\curl\left[\chi(x)
 \left\{\beta_{*,1}X_2-\beta_{*,2}X_1
                     -\tfrac12\omega_*|X|^2\right\}\right],\\
 X=x-(0.5,0.5),\qquad
 \beta_*=V_*-\omega_*J(c_*-(0.5,0.5)).
 \end{gathered}
\]
The radial cutoff equals one for $|X|\le0.40$ and zero for
$|X|\ge0.49$. In the intervening annulus it is
\[
 \chi=1-2772\int_0^s r^5(1-r)^5\,dr,
 \qquad s=\frac{|X|^2-0.40^2}{0.49^2-0.40^2}.
\]
This cutoff is $C^5$. It covers the body, the kernel supports and the
coarse interpolation cells for every computed configuration in the
archive; the code checks a conservative bound at every step.
The velocity is divergence free, vanishes on the outer wall, and is
rigid inside the exact body. The power two in \eqref{eq:num-exact-velocity}
retains nonzero exterior shear at the interface. In particular, this is
not a zero-traction manufactured test.

The exterior force is constructed from the smooth ambient field
\begin{equation}\label{eq:num-ambient-field}
 \widetilde u_*(t,x)=g_*(t,x)+\curl\{\alpha(t)W(x)\phi(t,x)^2\},
 \qquad f=\rho_f\partial_t\widetilde u_* -\mu\Delta\widetilde u_*.
\end{equation}
The positive-part operation is absent from this ambient extension.
In every discrete load integral, $f(t_n,x)$ is restricted to the
\emph{computed} exterior $F(q_h^n)$. This distinction matters when the
computed and reference bodies do not coincide: clipping the applied
force to the reference exterior would define a different method and
would not give the smooth ambient data assumed in the analysis.
No manufactured reference acceleration is inserted as an interior
fluid load.

On the exact interface, $n_* =\nabla\phi/|\nabla\phi|$ and direct
stress evaluation yields
\begin{equation}\label{eq:num-traction}
 \sigma_* n_*=-2\mu\alpha W|\nabla\phi|^2J n_*.
\end{equation}
The external body data are the continuous physical Newton loads
\[
 F_e=m_s\dot V_*-\int_{\Gamma(q_*)}\sigma_*n_*\,ds,
 \qquad
 T_e=I_s\dot\omega_*
       -\int_{\Gamma(q_*)}J(x-c_*)\cdot\sigma_*n_*\,ds.
\]
They depend on time alone and are evaluated without numerical fluid
coefficients. The stress integrals use 128 equally spaced angular
points; the parametrized integrands reduce to smooth trigonometric
polynomials and the reported independent stress checks agree to
roundoff. The fluid and body forcing therefore come from a continuous
PDE--ODE solution, rather than from a discrete matrix residual.
Endpoint evaluation of these data is an approximation of the temporal
load in \eqref{eq:coupled-load-consistency}; it contributes a load
consistency error and is not identified with exact time averaging.

\subsection{Discrete constraints, transfer and diagnostics}
The coarse Cartesian spacing is $h=1/M$. The complete clamped
bicubic Hermite streamfunction space is retained, and selected
cells receive four center Hermite enrichment modes on their four
half-cells. The resulting velocity space is conforming and exactly
divergence free. Selection follows a narrow ring around the computed
ellipse and alternates between its left and right sides each step.
This changes the active space while keeping its coarse subspace.
The kernel is a nonnegative, symmetric tensor-product smooth bump
with support radius bounded by $\eps=h/2$. Each one-dimensional
kernel quadrature is split symmetrically at Cartesian polynomial
breakpoints and normalized to unit mass, preserving its zero first
moment. The surface partition has equal angular panels, with panel
count equal to the ceiling of ellipse perimeter divided by $h$.
For the interior moments, we intersect the reference ellipse with
Cartesian squares of side $h$, retain every positive-area intersection,
and transport these cells by the computed rigid motion. Thus the
cell diameter is at most $\sqrt2h$, even for small cut cells.

Both constraint families are assembled as
$C(q_h^n)u_h^n-R(q_h^n)\xi_h^n=0$. Their right-hand rigid averages use
the same positive quadrature as their fluid counterparts. The
coarse rigid lifting modes consequently satisfy the assembled
constraints to roundoff. Surface and volume constraints are not
replaced by pointwise no-slip or exact interior rigidity. Their
remaining physical defects are measured separately.
The linear joint step includes the skew translational block
$m_f\omega_h^{n-1}J$ and uses the full previous state in the constant
mass pairing. A row-space singular value decomposition removes
algebraic redundancy; the relative rank tolerance is $10^{-12}$.
The resulting nonsymmetric Schur system is solved by LU factorization.
The initial state is a joint $M$-orthogonal projection of
$(u_*(0),\xi_*(0))$, with exact initial pose. For example, at $M=24$
this projection changes the initial body velocity by
$\NumInitialBodyError$ in its three-component Euclidean norm;
fixing it back to the reference value would change the initialization.

Mass and stiffness integrals are polynomial-exact with four-point
Gauss rules on Cartesian half-cells. The default kernel, surface,
volume, regular-load, curved-cut-load and sharp-trace rules have orders
$6,4,4,6,10,10$, respectively. The stronger-quadrature control raises
these to $10,8,6,10,16,16$. Curved load integration is split at exact
conic intersections, including the moving computed ellipse.
The interior-defect diagnostic uses a separate order-eight rule
(order twelve in the stronger control). It is not used to impose the
constraints or solve the equations.

The reported final fluid errors compare $u_h(T)$ and $u_*(T)$ at the
same physical points in the whole box, with the reference rigid
extension inside $B(q_*(T))$. Their relative denominators are the
corresponding exact fluid norms. They are \emph{unaligned} diagnostics,
not the geometry-aligned error in
\eqref{eq:coupled-convergence-aligned}. Body position, angle,
translation-velocity and angular-velocity errors are absolute.
We also record the physical defects
\[
 S^2=\sum_n\tau\norm{u_h^n-\mathcal R_{q_h^n}\xi_h^n}
                         _{L^2(\Gamma(q_h^n))}^2,
 \qquad
 D^2=\sum_n\tau\norm{u_h^n-\mathcal R_{q_h^n}\xi_h^n}
                         _{L^2(B(q_h^n))}^2.
\]
These are nodal sums, not exact continuous-time integrals. Sharp
surface traces are integrated after splitting the ellipse at all
Cartesian polynomial crossings. A separate order-eight versus
order-sixteen interior integration at the same saved $M=24$ final
state changes its rigidity norm by relative
$\NumDiagnosticQuadChange$. This diagnostic check does not constitute
a quadrature-error theorem.

\begin{figure}[tb]
 \centering\includegraphics[width=\linewidth]{numerics/figures/coupled_geometry.pdf}
 \caption{A computed translating and rotating body. Left: the final
 $M=24$ manufactured case, showing the actual enriched Cartesian
 region and transported interior cells; the dashed ellipse is the
 initial body. Right: computed center trajectories. The perturbed
 case receives an additional fluid load with unchanged body loads.}
 \label{fig:coupled-geometry}
\end{figure}

\subsection{Refinement and controlled changes}
The archive contains eight runs. The three spatial cases use
$M=12,24,48$, $N=80$, and $\tau=T/N=0.00625$, with an active-space
change at every step. Four controls start from the $M=24$ case:
a half time step ($N=160$); a genuinely fixed active Cartesian
basis while the body and all constraint geometries still move;
stronger quadrature; and a perturbation of the fluid forcing only.
The eighth run turns off both fluid and body external loads.
All runs maintain positive wall clearance.

\begin{table}[tb]
 \centering\small
 \begin{tabular}{rrrrrr}
\toprule
$M$ & Fluid $L^2$ (\%) & $|c_h-c|$ & $|\theta_h-\theta|$ & $|V_h-V|$ & $|\omega_h-\omega|$\\
\midrule
12 & 49.600 & $2.15\times10^{-3}$ & $3.56\times10^{-2}$ & $2.65\times10^{-3}$ & $9.33\times10^{-2}$\\
24 & 12.696 & $2.11\times10^{-4}$ & $6.16\times10^{-3}$ & $6.32\times10^{-4}$ & $2.13\times10^{-2}$\\
48 & 1.999 & $1.99\times10^{-4}$ & $3.43\times10^{-3}$ & $2.90\times10^{-4}$ & $1.36\times10^{-2}$\\
\bottomrule
\end{tabular}

 \caption{Errors at $T=0.5$ for the coupled manufactured solution,
 with $N=80$ and dynamic refinement at every step. The fluid column
 is a percentage; all rigid-body columns are absolute errors.}
 \label{tab:coupled-spatial}
\end{table}

Table~\ref{tab:coupled-spatial} and
Figure~\ref{fig:coupled-convergence} show decreasing fluid errors
and interior/surface defects. The coarsest fluid error is substantial;
the narrow fixed lift transition is only poorly resolved at $M=12$.
The position error levels off between $M=24$ and $48$ at the fixed
time step. We infer neither an asymptotic spatial rate nor a dominant
error source from these three resolutions. In the $M=24$ half-step
control, the position error decreases while the angle error increases;
finite-resolution cancellation is possible. One temporal control
does not establish a temporal order or monotone convergence of all
body components.

\begin{figure}[tb]
 \centering\includegraphics[width=\linewidth]{numerics/figures/coupled_convergence.pdf}
 \caption{Finite-resolution observations at fixed $N=80$.
 The fluid errors are measured without geometry alignment.
 The distinct body components and nonzero moment defects are retained;
 no fitted asymptotic slope is asserted.}
 \label{fig:coupled-convergence}
\end{figure}

\begin{table}[tb]
 \centering\small
 \begin{tabular}{lrrrr}
\toprule
Control & Relative fluid $L^2$ & $\Delta c$ & $\Delta V$ & $\Delta\omega$\\
\midrule
Fixed active basis & $2.00\times10^{-4}$ & $4.15\times10^{-5}$ & $1.27\times10^{-4}$ & $5.81\times10^{-4}$\\
Half time step & $2.47\times10^{-4}$ & $8.87\times10^{-5}$ & $1.07\times10^{-4}$ & $8.70\times10^{-4}$\\
Stronger quadrature & $5.90\times10^{-5}$ & $1.37\times10^{-6}$ & $3.38\times10^{-6}$ & $1.49\times10^{-5}$\\
Fluid-force perturbation & $4.55\times10^{-2}$ & $1.37\times10^{-3}$ & $5.25\times10^{-3}$ & $1.58\times10^{-1}$\\
\bottomrule
\end{tabular}

 \caption{Changes from the dynamic $M=24$, $N=80$ baseline at $T$.
 The first column of values is the fluid difference divided by the
 baseline fluid $L^2$ norm; the remaining columns are absolute
 differences in position and rigid velocities. The last row measures
 a physical forcing response, not an exact-solution error.}
 \label{tab:coupled-controls}
\end{table}

The fixed-active-basis run has exactly zero mesh changes; it still
uses the computed moving volume and surface moments. The
stronger-quadrature control changes the final fluid velocity by
relative $\NumQuadFluidDifference$. These comparisons isolate useful
implementation sensitivities but do not prove that the default
quadrature error is negligible in every norm.
For the feedback test we add only
\[
 \Delta f(t,x)=30\sin(\pi t/T)\curl W(x)
\]
to the ambient fluid force, again integrated over the computed
exterior, and leave $F_e,T_e$ unchanged. The final body center changes
by $\NumFeedbackPosition$ and its angular velocity by
$\NumFeedbackAngularVelocity$ from baseline.
Figure~\ref{fig:coupled-dynamics} displays this response. It provides a
direct check that the trajectory is a coupled unknown: changing only
fluid forcing changes body motion. No exact-solution errors are
reported for this perturbed problem or for the unforced problem.

\begin{figure}[tb]
 \centering\includegraphics[width=\linewidth]{numerics/figures/coupled_dynamics.pdf}
 \caption{Computed body velocities with unchanged external body
 force and torque but a changed fluid load. The dashed curve is the
 manufactured reference for the baseline problem only; it is not an
 exact solution for the perturbed problem.}
 \label{fig:coupled-dynamics}
\end{figure}

\subsection{Energy and independent implementation audits}
For the unforced run, the discrete joint energy decreases from
$\NumUnforcedInitialEnergy$ to $\NumUnforcedFinalEnergy$ with no
positive nodal increment. Figure~\ref{fig:coupled-energy} plots this
energy, the separately estimated physical energy, and the transfer
loss. The exact algebraic identity concerns
$\tfrac12\norm{X_h^n}_M^2$; the physical energy estimate subtracts
interior fluid kinetic energy and adds full solid kinetic energy.
They are not identified at finite resolution. Across the eight runs
the largest sampled gap is $\NumEnergyGap$, with the accuracy of the
interior integral subject to the stated diagnostic quadrature.

The maximum absolute per-step energy residual is
$\NumStepEnergyResidual$ and the maximum cumulative balance residual
is $\NumEnergyResidual$. The latter checks
\[
 E_h^n-E_h^0+\sum_{j=1}^n\tau a(u_h^j,u_h^j)
 +\frac12\sum_{j=1}^n\norm{X_h^j-X_h^{j-1}}_M^2
 -\sum_{j=1}^n\tau\mathcal L_h^j(X_h^j)=0.
\]
The maximum gyro power is $\NumGyroWork$, the assembled constraint
residual is $\NumConstraintResidual$, the common-lift feasibility
residual is $\NumLiftResidual$, and the joint projection jump-split
residual is $\NumProjectionResidual$. The saved body states also
satisfy the computed-pose recurrence with maximum absolute residual
$\NumPoseResidual$. These are algebraic and implementation checks,
not estimates of PDE truncation error.

\begin{figure}[tb]
 \centering\includegraphics[width=\linewidth]{numerics/figures/coupled_energy.pdf}
 \caption{Unforced coupled dynamics under repeated space changes.
 Joint energy decreases; the physical-energy estimate is visually
 close but has a different finite-resolution definition. Orthogonal
 projection removes energy, and the cumulative balance closes to
 floating-point accuracy.}
 \label{fig:coupled-energy}
\end{figure}

Three standalone audit programs supplement the saved-state audit.
First, exterior stresses reconstructed directly from analytic velocity
gradients recover \eqref{eq:num-traction}; independent interior
integration recovers the Eulerian fictitious-inertia correction,
physical Newton balance, and zero rigid Reynolds energy flux.
Second, a small joint step agrees with a direct dense mixed-system
solve to relative $1.35\times10^{-14}$ and satisfies joint projection
Pythagoras. That projection preserves the mass pairings with the
current cutoff rigid test modes; this is not asserted to be global
physical momentum conservation in a bounded no-slip box.
Third, an intentionally offset computed body gives quadrature points
inside the reference body but outside the computed body. The ambient
force there is checked against the smooth exterior formula and its
time derivative, demonstrating that reference-body clipping is absent.
The archive contains all input configurations, final coefficients,
computed pose and velocity histories, energy terms, independent audit
reports, and scripts that regenerate every table and figure.

\FloatBarrier
\section{Relation to the prescribed-motion framework and limitations}
\label{sec:discussion}
The present construction shares the background Stokes operator,
retained Cartesian coarse space, regularized moment enforcement,
orthogonal transfer, and moving-collar recovery with Parts~I--II.
Its continuous model reduces to prescribed motion when the rigid
trajectory is supplied externally. The \emph{discrete} construction
has an additional ingredient: volume moments are needed to recover
the physical rigid interior when its acceleration is unknown.
Freezing the body velocities therefore gives an interior-completed
prescribed-motion method, not literally the surface-only scheme of
Part~II. This distinction prevents an incorrect assertion that
surface no-slip alone legitimizes subtracting displaced-fluid mass.

The positive excess-mass restrictions make the ambient kinetic form
an inner product on independent fluid and rigid variables. They
permit a current-space orthogonal projector with constants independent
of regularization and mesh history. The physical energy of an exact
rigid interior can remain positive outside this parameter regime;
the present restriction is a property of the chosen proof and
discrete ambient formulation. Our constants may depend on inverse
excess mass and inertia. They provide no uniform statement as either
quantity approaches zero.

The state-space energy is an exact discrete identity. At finite
resolution it includes interior fluid motion that is only
approximately rigid. Proposition~\ref{prop:surrogate-physical-energy}
quantifies its difference from the physical exterior-fluid and
rigid-body kinetic energy. Conversely, the gyroscopic correction is
invisible to that energy identity: it performs zero work. Energy
tests alone cannot detect its omission. The momentum equations and
the independent manufactured-force audit are consequently necessary
parts of verification.

The numerical geometry is genuinely computed. The proof does not
assume that it equals the exact trajectory, nor does it assume
convergence of a surface multiplier to infer the body acceleration.
Instead, interior and surface reactions enter through consistency
defects of coupled test functions, and an alignment map compares
the two configurations. The mapping is used only in the analysis;
the Eulerian mesh is not transported. The discrete geometry update
and lagged angular coefficient are specified parts of the algorithm,
not an unresolved nonlinear monolithic solve.

A smooth exact solution with a positive clearance is assumed on
the interval of interest. This paper does not prove existence of
that solution for arbitrary weak data or establish a collision law.
The convergence argument controls the computed clearance by closeness
to that exact configuration. It also requires the stated spatial
regularity of an ambient extension of the fluid load. An arbitrary
load discontinuity across a separately prescribed moving surface
would require additional geometric consistency analysis.

Geometry-aligned energy convergence and same-point Eulerian energy
convergence answer different questions. A small displacement of an
interface across which the velocity gradient jumps produces a strip
of gradient mismatch. Its $L^2$ size is generally proportional to
the square root of the displacement. Consequently, a weaker
same-point energy bound does not show that the time integrator or
body trajectory has that weaker order. Nor do the upper bounds
assert sharp rates for all smooth data.

All theoretical constraints, kernels, and integrals are exact.
The computations use quadrature and finite-precision linear algebra;
they verify selected behavior and report those additional errors.
There is no pressure estimate, full multiplier convergence theorem,
adaptive marking result, or adaptive optimality result. The refined
patch may change arbitrarily, but refinement of the retained coarse
grid is part of the limiting sequence. Multiple bodies, general
Navier--Stokes convection, and lighter-body ambient formulations
require further analysis.

\section{Machine-checked algebra and scope of verification}
\label{sec:formal-status}

The accompanying Lean project contains 48 kernel-checked theorems:
35 unchanged declarations inherited from Part~II and 13 additions for
the coupled formulation. The complete project was compiled with Lean
4.19.0 and a pinned Mathlib revision. The six proof modules were then
checked separately and their axiom dependencies printed. Every
declaration passed; the reported foundations are only
\texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}.
There are no proof admissions or custom axioms. The compiler output,
dependency lockfile, source hashes, and exact commands are included
in the repository. Lean and Mathlib provide the verification framework
\citep{demoura2021,mathlib2020}.

The nine additions in \texttt{Coupled.lean} construct a genuine
Hilbert product using square-root mass coordinates, identify its
inner product and squared norm, and prove positive definiteness
under positive excess mass and inertia. The fluid Hilbert norm may
already contain $\rho_f$; a separate checked identity makes the
explicit encoding
$(\sqrt{\rho_f}\,u,\sqrt{m_e}\,V,\sqrt{I_e}\,\omega)$
and all three coefficients of \eqref{eq:mass-inner-product} visible.
The module also checks the exact step and cumulative energy identities
with Mathlib's actual orthogonal projector, the zero work of the
planar quarter-turn, and reaction-power cancellation using genuine
adjoint operators. At finite resolution the resulting positive norm
is the discrete energy surrogate; its identification with physical
energy requires the analytical interior-rigidity argument.

The four additions in \texttt{Recurrence.lean} combine energy and
pose-error inequalities and establish a discrete Gronwall estimate
with cumulative dissipation and the factor
$\exp(\sum_n\gamma_n)$. The nonnegative growth coefficients need
not have a uniformly bounded maximum. Their analytic bounds and the
consistency residuals are explicit hypotheses. A vector estimate for
the lagged kinematic update is checked with the stated normalization
$0<\tau_n\le1$; this normalization belongs to that error estimate,
not to the unrestricted discrete energy identity.

These checks establish the indicated algebra and finite-sum arguments,
not a formal proof of the full PDE convergence theorem. The physical
Eulerian inertia derivation, regularized volume and surface estimates,
pose alignment, moving-collar recovery, regularity assumptions, and
clearance bootstrap remain ordinary mathematical proofs. In particular,
zero gyroscopic work does not prove that the gyroscopic coefficient
has been derived correctly from the physical equations. The numerical
checks supply a further, finite-resolution assessment of the implemented
scheme; neither compiler acceptance nor those computations replace the
analytical hypotheses of the convergence theorem.

\section*{AI use, human understanding, and verification limits}
The research direction, scope, and revision requests were provided by Sida He.
OpenAI ChatGPT/Codex agents generated most of the mathematical derivations,
manuscript text, numerical implementation, and Lean formalization, and performed
automated literature searches and internal checks. This work is therefore
disclosed as primarily AI-generated text, rather than merely language editing.

At the preparation date of this version, the author reports that he does not
understand the mathematical proofs and has not independently verified them.
The intended Hexagon disclosure is \emph{Human understanding: no parts}, with
respect to the proofs. No independent human expert verification or external
peer review of the proofs is claimed. Internal reviews by additional AI agents
do not constitute independent human mathematical review.

The Lean checks described above cover selected algebraic identities and
finite-step arguments only. They do not formalize the full PDE convergence
theorems or establish their analytic hypotheses. Numerical experiments are
implementation checks and illustrations, not proofs. The original proof source,
dependency pins, numerical results, and recorded build logs are retained in the
companion reproducibility material. This preparation revision does not claim a
new Lean compilation or a new numerical experiment. The manuscript is offered
for critical scrutiny; its correctness and novelty are not certified by these
disclosures or by repository acceptance.

\paragraph{Relationship to companion manuscripts.} The other parts of this series are Part~I \citep{parti2026}, and Part~II \citep{partii2026}. They are cited as unpublished companion manuscripts; no public identifier or acceptance is claimed. Each part has its own hypotheses and scope. The series is not asserted to be a chain of special-case theorems.

\paragraph{Availability of reproducibility material.} A separate versioned package has been prepared with the Lean source, dependency lockfiles, numerical code, and archived results. No public repository URL or archive identifier has been assigned to that package at the preparation date of this manuscript. The mathematical source submitted to Hexagon does not itself contain the Lean project.

\end{document}